\documentclass[11pt,a4paper]{amsart}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{booktabs,array,longtable,tabularx}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{seqsplit}
\usepackage{url}
\usepackage{listings}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc,backgrounds,fit}
\usepackage[colorlinks=true,linkcolor=blue!55!black,citecolor=blue!55!black,urlcolor=blue!55!black,bookmarks=true,pdfauthor={Luca Di Mauro},pdftitle={The Modal Logic of Forcing on Rooted CTM Cones}]{hyperref}

\usepackage[expansion=true]{microtype}

\numberwithin{equation}{section}
\newcommand{\Lean}{\textup{\textsc{Lean}}\,4}
\newcommand{\lean}[1]{\nolinkurl{#1}}
\newcommand{\leanfile}[1]{\nolinkurl{#1}}
\newcommand{\leanlong}[1]{{\footnotesize\nolinkurl{#1}}}
\newcommand{\leanfilelong}[1]{{\footnotesize\nolinkurl{#1}}}
\newcommand{\leanmodule}[1]{\texorpdfstring{\texttt{\protect\seqsplit{#1}}}{#1}}
\newcommand{\ZFC}{\ensuremath{\mathrm{ZFC}}}
\newcommand{\Sfourtwo}{\ensuremath{\mathsf{S4.2}}}

\newcommand{\stdax}{\texttt{[propext,\allowbreak\ Classical.choice,\allowbreak\ Quot.sound]}}
\newcommand{\Pstatus}{\textbf{[P]}}
\newcommand{\Cstatus}{\textbf{[C]}}
\newcolumntype{Y}{>{\raggedright\arraybackslash}X}
\lstdefinestyle{lean}{
  basicstyle=\ttfamily\scriptsize,
  columns=fullflexible,
  keepspaces=true,
  showstringspaces=false,
  frame=single,
  breaklines=true,
  breakatwhitespace=false,
  literate={α}{{$\alpha$}}1 {β}{{$\beta$}}1 {γ}{{$\gamma$}}1 {δ}{{$\delta$}}1
    {ε}{{$\varepsilon$}}1 {η}{{$\eta$}}1 {θ}{{$\theta$}}1 {κ}{{$\kappa$}}1
    {λ}{{$\lambda$}}1 {μ}{{$\mu$}}1 {ν}{{$\nu$}}1 {π}{{$\pi$}}1
    {ρ}{{$\rho$}}1 {σ}{{$\sigma$}}1 {τ}{{$\tau$}}1 {φ}{{$\varphi$}}1
    {ψ}{{$\psi$}}1 {ω}{{$\omega$}}1 {ℵ}{{$\aleph$}}1 {ℙ}{{$\mathbb P$}}1
    {ℕ}{{$\mathbb N$}}1 {ℤ}{{$\mathbb Z$}}1 {ℝ}{{$\mathbb R$}}1
    {∅}{{$\varnothing$}}1 {∈}{{$\in$}}1 {∉}{{$\notin$}}1
    {≤}{{$\leq$}}1 {≥}{{$\geq$}}1 {×}{{$\times$}}1
    {→}{{$\to$}}1 {↔}{{$\leftrightarrow$}}1 {↦}{{$\mapsto$}}1
    {∃}{{$\exists$}}1 {∀}{{$\forall$}}1 {∧}{{$\wedge$}}1
    {∨}{{$\vee$}}1 {¬}{{$\neg$}}1 {⊢}{{$\vdash$}}1
    {⊨}{{$\vDash$}}1 {∪}{{$\cup$}}1 {∩}{{$\cap$}}1
    {⊆}{{$\subseteq$}}1 {⊂}{{$\subset$}}1 {≃}{{$\simeq$}}1
    {∏}{{$\prod$}}1 {∑}{{$\sum$}}1 {∞}{{$\infty$}}1
    {⇒}{{$\Rightarrow$}}1 {⇔}{{$\Leftrightarrow$}}1 {⇐}{{$\Leftarrow$}}1
    {□}{{$\Box$}}1 {◇}{{$\Diamond$}}1 {⊤}{{$\top$}}1 {⊥}{{$\bot$}}1
    {Γ}{{$\Gamma$}}1 {Δ}{{$\Delta$}}1 {Λ}{{$\Lambda$}}1
    {↪}{{$\hookrightarrow$}}1 {≠}{{$\neq$}}1 {≡}{{$\equiv$}}1
    {∘}{{$\circ$}}1 {∼}{{$\sim$}}1 {∥}{{$\parallel$}}1
    {⊓}{{$\sqcap$}}1 {⊔}{{$\sqcup$}}1 {∇}{{$\nabla$}}1
    {⟨}{{$\langle$}}1 {⟩}{{$\rangle$}}1 {⟦}{{$\llbracket$}}1 {⟧}{{$\rrbracket$}}1
    {⌊}{{$\lfloor$}}1 {⌋}{{$\rfloor$}}1 {⌈}{{$\lceil$}}1 {⌉}{{$\rceil$}}1
    {✕}{{$\times$}}1 {•}{{$\bullet$}}1 {·}{{$\cdot$}}1 {⋯}{{$\cdots$}}1
    {∗}{{$\ast$}}1 {≈}{{$\approx$}}1 {≅}{{$\cong$}}1
    {⦃}{{$\lbrace$}}1 {⦄}{{$\rbrace$}}1 {⟂}{{$\perp$}}1
    {⊙}{{$\odot$}}1 {⊕}{{$\oplus$}}1 {⊗}{{$\otimes$}}1
    {∂}{{$\partial$}}1 {∀ᵐ}{{$\forall^{\mathrm m}$}}1
    {ι}{{$\iota$}}1 {χ}{{$\chi$}}1 {ζ}{{$\zeta$}}1
    {ξ}{{$\xi$}}1 {ο}{{$o$}}1 {υ}{{$\upsilon$}}1
    {ϕ}{{$\phi$}}1 {ϖ}{{$\varpi$}}1 {ς}{{$\varsigma$}}1
    {ϱ}{{$\varrho$}}1 {ϑ}{{$\vartheta$}}1 {Ω}{{$\Omega$}}1
    {Θ}{{$\Theta$}}1 {Ξ}{{$\Xi$}}1 {Π}{{$\Pi$}}1
    {Σ}{{$\Sigma$}}1 {Φ}{{$\Phi$}}1 {Ψ}{{$\Psi$}}1
    {₀}{{$_0$}}1 {₁}{{$_1$}}1 {₂}{{$_2$}}1 {₃}{{$_3$}}1
    {₄}{{$_4$}}1 {₅}{{$_5$}}1 {₆}{{$_6$}}1 {₇}{{$_7$}}1
    {₈}{{$_8$}}1 {₉}{{$_9$}}1
}

\expandafter\def\expandafter\UrlBreaks\expandafter{\UrlBreaks\do\_%
  \do\a\do\b\do\c\do\d\do\e\do\f\do\g\do\h\do\i\do\j\do\k\do\l\do\m%
  \do\n\do\o\do\p\do\q\do\r\do\s\do\t\do\u\do\v\do\w\do\x\do\y\do\z%
  \do\A\do\B\do\C\do\D\do\E\do\F\do\G\do\H\do\I\do\J\do\K\do\L\do\M%
  \do\N\do\O\do\P\do\Q\do\R\do\S\do\T\do\U\do\V\do\W\do\X\do\Y\do\Z%
  \do\0\do\1\do\2\do\3\do\4\do\5\do\6\do\7\do\8\do\9}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\title[Rooted CTM Cones and S4.2]{The Modal Logic of Forcing on Rooted CTM Cones\\
\mdseries\normalsize A Lean~4 Monograph on the Hamkins--L\"owe Theorem, Constructibility, Internal $\Delta$-Systems, and FSS2 Buttons}
\author[L. Di Mauro]{Luca Di Mauro}
\thanks{University of Catania, Catania, Italy. Research developed within the Open Math OS international research programme (SAIR Foundation). Repository: \url{https://github.com/LucaDiMauro96/Hamkins-Lowe-S42-Lean4}.}
\date{December 2026}

\begin{document}
{\fontencoding{OT1}\fontfamily{lmr}\fontseries{m}\fontshape{n}\fontsize{9}{11}\selectfont\setbox0=\hbox{A}}
\begin{abstract}
\noindent
Hamkins and L\"owe proved that, if \(\ZFC\) is consistent, the
\(\ZFC\)-provable modal principles of set forcing are exactly \(\Sfourtwo\).
We formalize a rooted CTM version of this equivalence in \Lean{} and Mathlib4:
for every countable transitive \(\ZFC\) model \(r\) realizing a genuine closed
\(V=L\) sentence, and every modal formula \(\varphi\),
\(\operatorname{S42Derivable}\varphi\) if and only if
\(\operatorname{CTMForcingValidAt}r\varphi\). Validity ranges over first-order
sentence valuations on the forcing cone above \(r\), not unrestricted external
valuations on all CTMs: Woodin non-amalgamation yields an external valuation
falsifying an \(\Sfourtwo\) axiom.

The proof combines three components. First, global canonicalization, rooted
filtration, and intrinsic baled-pre-tree unraveling reduce countermodels to
finite pre-lattices. Second, internal G\"odel--Tarski satisfaction, Hessenberg
codes, pointwise condensation \(c(L_\beta)=L_{c\beta}\), and pivotal internal
\(\Delta\)-systems supply the constructible arithmetic and chain conditions.
Third, positive de dicto GCH switches at current stages
\(\aleph_{\omega+m+1}\) and normalized FSS2 buttons
\(\aleph_{n+2}^L\hookrightarrow\mathcal P(\aleph_n^L)\) realize finite control
patterns by ascending single-factor extensions.

On the completeness side, \lean{modalToSentenceValuation} translates modal
control labels into first-order sentences, so every nonderivable formula is
falsified at the root itself. The unraveling is noncomputable and uses
\lean{Classical.choice}; no choice-free construction or packaged decision
procedure is claimed.

\begingroup
\raggedright
The artifact comprises 17 canonical modules and 114,632 lines, with no
\texttt{sorry}. All principal declarations use only \stdax{}.\par
\endgroup

\noindent Source: \url{https://github.com/LucaDiMauro96/Hamkins-Lowe-S42-Lean4}.
\end{abstract}
\maketitle

\section{Introduction}
\label{sec:introduction}
\enlargethispage{2pt}

\subsection{Rooted CTM forcing as a modal semantics}

Hamkins and L\"owe interpreted \(\Box\varphi\) as ``\(\varphi\) holds in every
set-forcing extension''. Assuming that \(\ZFC\) is consistent, their 2008
theorem identifies the \(\ZFC\)-provably valid modal principles of forcing with
the modal theory
\(\Sfourtwo\) \cite{HamkinsLowe2008}. The completeness direction is not a
routine soundness proof: it requires enough independent controls to reproduce
finite Kripke configurations by forcing extensions. Buttons provide persistent
statements that can be pushed, switches provide independently reversible
statements, and ratchets provide directed progress through a family of states.

The artifact developed here performs that construction with first-order
sentences evaluated on countable transitive ZFC models
\cite{Lean4,Mathlib2020}. The central semantic definition is deliberately
rooted.

\begin{definition}[Rooted sentence validity]
The predicate \lean{CTMForcingValidAt} quantifies over every assignment of
first-order sentences to the propositional atoms, and evaluates the resulting
modal formula at one chosen CTM:
\end{definition}

\begin{lstlisting}[style=lean]
def CTMForcingValidAt {α : Type (u + 1)} (r : CTM.{u})
    (φ : ModalFormula α) : Prop :=
  ∀ σ : α → SetSentence, Satisfies (sentenceForcingFrame σ) r φ
\end{lstlisting}

Here \lean{CTM} is the subtype of countable \lean{ZFCTransModel} structures.
Since the accessibility relation of \lean{sentenceForcingFrame} is
\lean{CTMForcingExtends}, modal quantification at \(r\) ranges over the forcing
cone above \(r\), not over an arbitrary class of unrelated CTMs.

\begin{definition}[Unrestricted external validity, for comparison]
The earlier \lean{ExternalForcingValid} predicate instead admits every external
predicate valuation on CTMs:
\end{definition}

\begin{lstlisting}[style=lean]
def ExternalForcingValid {α : Type (u + 1)}
    (φ : ModalFormula α) : Prop :=
  ∀ (V : α → CTM.{u} → Prop) (M : CTM.{u}),
    Satisfies (ctmForcingFrame V) M φ
\end{lstlisting}

These notions must not be interchanged. An external valuation can encode the
two branches of a non-amalgamating pair; a valuation generated by first-order
sentences is constrained by the concrete forcing-box syntax.
Section~\ref{sec:woodin} proves both the failure of unrestricted external
S4.2 soundness and the positive \(.2\) law for the sentence semantics used by
the main theorem.

\subsection{The rooted theorem in \leanmodule{Phase19.RootedAssembly}}

The final declaration in \leanfile{Standalone/HL/HamkinsLoweFinal.lean} is the
following, with no residual semantic constructor premise.

\begin{lstlisting}[style=lean]
theorem hamkins_lowe_unconditional_rooted
    {α : Type (u + 1)} (r : CTM.{u})
    (hr : CTMRealizeIn r SatisfactionExtraction.V_eq_L_sentence.{u})
    (φ : ModalFormula α) :
    S42Derivable φ ↔ CTMForcingValidAt r φ
\end{lstlisting}

\begin{theorem}[Rooted Hamkins--L\"owe equivalence]
Let \(r\) be a CTM satisfying the closed sentence \(V=L\). For every modal formula
\(\varphi\) in the indicated universe, \(\varphi\) is derivable in the Hilbert
calculus for \(\Sfourtwo\) if and only if it is valid at \(r\) under every
first-order sentence valuation.
\end{theorem}

The fully qualified declaration is
\lean{Phase19.RootedAssembly.hamkins_lowe_unconditional_rooted}. The word
``unconditional'' means that the theorem does not take a selected generic,
forcing seed, normalized-name bound, product-complement principle, shared low
prefix, or independent-control constructor as an additional assumption. It
does not eliminate the root hypothesis \(r\models V=L\), which is part of the
intended statement.

\begin{proof}[Proof sketch]
For soundness, argue by induction on the \(\Sfourtwo\) derivation.
Propositional tautologies and modus ponens are immediate. The distribution
scheme \(K\) follows directly from the implication clause for boxes, and
necessitation is preserved by quantifying over all successors. Axiom \(T\)
follows from reflexivity, axiom \(4\) from general two-step transitivity, and
axiom \(.2\) from the sentence-modal product theorem. Thus every derivable
formula is valid at \(r\) under every first-order sentence valuation.

For completeness, suppose that \(\varphi\) is not derivable. Finite-model
completeness gives a finite countermodel and a world falsifying \(\varphi\).
Restriction to the generated subframe at that world gives a finite rooted S4.2
countermodel. Its baled-pre-tree cover has finite joins and a surjective
bounded morphism onto this rooted countermodel. Choose one button and one switch per world of the unraveled
cover. The finite independent-control simulation then produces a sentence
valuation falsifying \(\varphi\) at the root, normalizing the switch pattern to
the root copy. Positive de dicto GCH switches supply the required reversible
flips with lower-coordinate preservation. The persistent FSS2
buttons are realized in the requested finite pattern by ascending bounded-Add
factors: each factor presses its own coordinate and preserves every other
coordinate currently false, using high-factor closure at lower indices and
normalized-name counting with \(\operatorname{SetAt}\) and current GCH at
higher indices. Thus rooted validity fails whenever derivability fails, which
proves the converse implication.
\end{proof}

\begin{remark}[Formalization in Lean 4]
The final declaration and its two immediate proof ingredients are:
\begin{itemize}[leftmargin=1.5em,itemsep=0pt,parsep=0pt,topsep=2pt]
  \item \lean{Phase19.RootedAssembly.hamkins_lowe_unconditional_rooted};
  \item \lean{hamkins_lowe_unconditional_rooted_of_smallSectionNameBound};
  \item \lean{concreteSmallSectionNameBoundConstructor}.
\end{itemize}
The concrete constructor accounts for the absence of selected-generic, seed,
normalized-name-bound, product-complement, shared-low-prefix, or
independent-control constructor premises. The detailed mathematical
components and their exact Lean interfaces are developed in
Sections~\ref{sec:preliminaries}--\ref{sec:switches-fss2}.
\end{remark}

\subsection{Countability, constructibility, and sentence valuations}
\label{sec:root-hypotheses}

The hypotheses of the main theorem perform three different jobs and should not
be treated as a single convenience assumption.

\paragraph{Countability supplies actual generics.}
A CTM is a \lean{ZFCTransModel} whose carrier is externally countable. Its
formula-internal Separation and Replacement, relativized power set, internal
choice and internal foundation support name evaluation, internal recursion,
and the proof that a packaged generic extension again satisfies \(\ZFC\). The
uniform forcing theorem itself is proved for every internal poset and is
conditional on a supplied generic filter. In the rooted control construction,
however, one must repeatedly produce generic filters, including fresh generics
over a second branch. Countability permits enumeration of the ground model's
internal dense sets and hence these constructions. It is also used in Woodin's
alternating Cohen extensions. Thus countability is not an artificial
restriction on the forcing relation; it is the existence principle behind the
concrete generic extensions used by the proof.

\paragraph{Constructibility supplies the initial arithmetic.}
The premise \(hr\) realizes a genuine closed sentence
\lean{SatisfactionExtraction.V_eq_L_sentence}, and its exact realization theorem
converts this to semantic \(V=L\) at the root. Pointwise condensation and
finite canonical GCH then hold at that root. In particular, every FSS2 button
is initially false: an internal injection
\(\aleph_{n+2}^L\hookrightarrow\mathcal P(\aleph_n^L)\) would contradict the
successor-cardinal structure supplied by GCH. Forcing extensions have the same
constructible carrier and extensionally equal canonical \(L\)-aleph stages, so
later nodes retain this common \(L\)-based reference without being assumed to
satisfy \(V=L\) again. Current GCH is not simply transferred to every node:
instead, local inactivity yields the enumeration and successor data required
by the normalized-name and condition-coding arguments. The theorem quantifies
over the supplied pair
\((r,hr)\); it does not construct such a root or prove that \(\ZFC\) is
consistent.

\paragraph{Sentence syntax separates rooted validity from external valuations.}
The predicate \lean{CTMForcingValidAt} assigns first-order set sentences to
propositional atoms. The concrete forcing box interprets a boxed sentence by
truth in every forcing extension of the current model. General two-step
iteration proves transitivity on this cone, while the fresh-generic product
argument proves \(.2\) without amalgamating two originally given branches.
Woodin non-amalgamation shows why this argument cannot be replaced by literal
directedness of the full CTM frame, and why arbitrary external predicate
valuations must be distinguished from first-order sentence valuations.

The translation is equally necessary for completeness. Modal control labels
are recursively converted to first-order sentences by
\lean{modalToSentenceValuation}, using \lean{ForceTranslationZFC} and the
concrete box at every nested modal operator. The theorem
\lean{satisfies_modalToSentenceValuation} identifies this translation with the
substituted modal evaluation. Consequently, a nonderivable formula yields a
first-order sentence valuation falsifying it at \(r\), not merely an external
valuation at an unspecified world. No full-frame control theorem outside the
rooted cone is inferred.

\begin{remark}[Derivability, not a packaged decision procedure]
Finite-model completeness establishes the finite-model property used by the
classical modal argument. The main equivalence concerns
\(\operatorname{S42Derivable}\) and rooted semantic validity; it does not
export a verified decision algorithm, a \lean{Decidable} instance, or a
complexity bound. Accordingly, no algorithmic-decidability claim beyond the
proved finite-completeness theorem is made here. Internal choice in a
\lean{ZFCTransModel} is an axiom of the modeled set theory, whereas
\lean{Classical.choice} belongs to Lean's metatheory; neither licenses a
choice-free description of the unraveling.
\end{remark}

\subsection{From finite S4.2 completeness to rooted forcing validity}

The project evolved through several independent but cumulative stages.

\paragraph{Modal core and internal models.}
Global canonicalization and rooted truth-code filtration yielded
\lean{s42_finite_completeness}. The six-formula example showed why raw finite
closures do not inherit canonical transitivity, and the six-world frame showed
why S4.2 does not supply finite joins; baled-pre-tree unraveling closed that
structural gap. In parallel, formula-internal \lean{ZFCTransModel} replaced
ambient power-set closure and external Replacement, whose older interface
forced all reals into the carrier, precluded countability, and collapsed
generic extensions to the ground model. Internal ZFC, countable subtypes and
packaged generic extensions made the forcing relation non-trivial.

\paragraph{Forcing and constructibility.}
First-order sentences replaced predicate-valued placeholders. General
two-step iteration supplied transitivity, while Woodin's non-amalgamating pair
refuted literal directedness. A concrete box and fresh ground--ground products
nevertheless proved sentence-modal \(.2\) without amalgamating the original
branches. Finite Tarski certificates then gave uniform satisfaction and a
closed \(V=L\) sentence. Hessenberg codes and pointwise condensation
\(c(L_\beta)=L_{c\beta}\) supplied the arithmetic for finite canonical GCH,
without identifying the whole collapse with a canonical level.

\paragraph{Shifted switches and normalized buttons.}
The fixed-\(L\) obstruction and the singular unshifted stage led to positive
de dicto stages \(\aleph_{\omega+m+1}\), with lower-preserving flips. The
required chain condition came from the internal pivotal \(\Delta\)-system
theorem, not from popular fibres or ambient cardinal transport. Normalized
small-section names, compatibility-reflecting factor inclusions and ascending
bounded-Add factors then realized every finite FSS2 pattern extending the
currently pressed buttons. The original \(\omega_n^L\)-noncardinality buttons
remain outside the claim, as explained in Section~\ref{sec:fss2}.

\subsection{Scope boundaries of the rooted formalization}

Three exclusions are maintained throughout the monograph. First, no
independence theorem is claimed for the original \(\omega_n^L\)-noncardinality
buttons. Second, no universal complement-preservation theorem is asserted for
every generic of the full-support FSS2 product: the formal argument uses finite
ascending iterations instead. Third, no full-frame independent-control theorem
outside the root cone is inferred. The ergodic layer is also kept separate:
Bernoulli/i.i.d. dynamics is proved, while arbitrary Markov dynamics, general
Birkhoff convergence and a faithful forcing/CH frequency lift remain outside
the completed result. Finally, the main theorem is universally quantified over
its inputs \(r\) and \(hr\): it neither constructs a CTM satisfying \(V=L\) nor
proves the consistency of ZFC.
\paragraph{Organization of the paper.}
Section~\ref{sec:preliminaries} develops the modal and forcing preliminaries:
finite filtration and baled pre-trees, relativized transitive ZFC semantics, and
symbolic Bernoulli dynamics. Section~\ref{sec:woodin} establishes box-soundness,
iteration principles, and Woodin non-amalgamation, while
Section~\ref{sec:arithmetic} supplies internal constructibility and pointwise
condensation. Section~\ref{sec:switches-fss2} combines positive de dicto GCH
switches, internal generalized \(\Delta\)-systems, and normalized FSS2 buttons to
realize the finite control patterns. Finally, Section~\ref{sec:formalization}
describes the modular architecture, verification and adversarial audits, release
artifacts, and the boundaries of the completed result.

\section{Preliminaries: Modal Logic S4.2 and Relativized Forcing}
\label{sec:preliminaries}

\subsection{S4.2 syntax and the Hilbert calculus in \leanmodule{HamkinsLoweModal}}
\label{sec:modal}

The modal language is an inductive type with atoms, falsity, implication and
\(\Box\). Derived connectives are defined rather than built into the grammar.

\begin{lstlisting}[style=lean]
public inductive ModalFormula (α : Type u) : Type u where
  | var : α → ModalFormula α
  | bot : ModalFormula α
  | imp : ModalFormula α → ModalFormula α → ModalFormula α
  | box : ModalFormula α → ModalFormula α
  deriving DecidableEq, Repr
\end{lstlisting}

A valued frame carries an accessibility relation and an atomic valuation.
Satisfaction follows the standard recursive clauses.

\begin{lstlisting}[style=lean]
public structure ModalFrame (W : Type u) (α : Type u) : Type (u + 1) where
  R : W → W → Prop
  V : α → W → Prop

public def Satisfies {W α : Type u} (F : ModalFrame W α) (w : W) :
    ModalFormula α → Prop
  | .var a => F.V a w
  | .bot => False
  | .imp φ ψ => Satisfies F w φ → Satisfies F w ψ
  | .box φ => ∀ v : W, F.R w v → Satisfies F v φ
\end{lstlisting}

The predicates \lean{IsReflexive}, \lean{IsTransitive} and
\lean{IsDirected} are bundled by \lean{IsS42Frame}. The calculus
\lean{S42Derivable} includes classical tautologies, modus ponens,
distribution \(K\), necessitation, \(T\), \(4\), and the Geach convergence
scheme \(.2\):
\[
  \Diamond\Box\varphi\Rightarrow\Box\Diamond\varphi.
\]

\begin{lstlisting}[style=lean]
public inductive S42Derivable {α : Type u} : ModalFormula α → Prop where
  | propTaut {φ : ModalFormula α} : PropTautology φ → S42Derivable φ
  | mp {φ ψ : ModalFormula α} :
      S42Derivable (φ ⇒ ψ) → S42Derivable φ → S42Derivable ψ
  | boxK (φ ψ : ModalFormula α) :
      S42Derivable (ModalFormula.box (φ ⇒ ψ) ⇒
        (ModalFormula.box φ ⇒ ModalFormula.box ψ))
  | nec {φ : ModalFormula α} :
      S42Derivable φ → S42Derivable (ModalFormula.box φ)
  | axT (φ : ModalFormula α) :
      S42Derivable (ModalFormula.box φ ⇒ φ)
  | ax4 (φ : ModalFormula α) :
      S42Derivable (ModalFormula.box φ ⇒ ModalFormula.box (ModalFormula.box φ))
  | ax2 (φ : ModalFormula α) :
      S42Derivable (ModalFormula.dia (ModalFormula.box φ) ⇒
        ModalFormula.box (ModalFormula.dia φ))
\end{lstlisting}

Theorems \lean{s42_soundness} and \lean{derives_sound} are proved by induction
on these constructors. The relation \lean{Derives} separately tracks finite
sets of hypotheses and supports the consistency arguments below.

\subsection{Finite completeness by canonicalization and filtration}

\begin{theorem}[Finite-model completeness]
If \(\varphi\) is valid at every world of every finite S4.2 frame, then
\(\varphi\) is derivable in \(\Sfourtwo\).
\end{theorem}

\begin{lstlisting}[style=lean]
public theorem s42_finite_completeness {α : Type u} {φ : ModalFormula α}
    (hfinite : ∀ {W : Type u} (G : ModalFrame W α), Finite W → IsS42Frame G →
      ∀ w : W, Satisfies G w φ) : S42Derivable φ
\end{lstlisting}

\begin{proof}[Proof mechanism]
Suppose \(\varphi\) is not derivable. Then \(\{\neg\varphi\}\) is consistent;
otherwise classical propositional reasoning would derive \(\varphi\). Extend
it to a globally maximal consistent set. In the canonical model, the
accessibility relation is reflexive by axiom \(T\), transitive by axiom \(4\),
and directed by axiom \(.2\). The canonical truth lemma identifies
satisfaction with membership, so the extending world falsifies \(\varphi\).

Now take \(\Phi\) to be the finite subformula closure of \(\varphi\), rooted at
that world. A filtration world is a Boolean truth code realized by an original
world reachable from the root. Instead of using accessibility of arbitrary
representatives, require every boxed formula in \(\Phi\) true at one
representative to remain true at the other. Reflexivity and transitivity are
immediate. Directedness is obtained by taking a common original successor and
then its truth code. Induction on the subformula-closed family proves truth
preservation: the reverse box direction uses the filtration relation and
reflexivity at the representative, while the forward direction uses original
accessibility. The resulting finite S4.2 countermodel contradicts the validity
hypothesis.
\end{proof}

\begin{remark}[Formalization in Lean 4]
The global extension is \lean{finite_mcs_extension}; the canonical laws are
\lean{canonical_R_refl}, \lean{canonical_R_trans}, and
\lean{canonical_R_directed}. The filtration relation is
\lean{RootedFiltration.Rel}, and the conclusion is
\lean{s42_finite_completeness}.
\end{remark}

This argument does not prove that a finite closure already carries a
transitive canonical relation. That separate issue is settled by the following
counterexample.

\subsection{The six-formula canonical-frame obstruction}

Let
\[
 C=\{p,\Box p,\neg p,\neg\Box p,\bot,\top\},
\]
and define
\[
 \Gamma=\{p,\Box p,\top\},\qquad
 \Delta=\{p,\neg\Box p,\top\},\qquad
 \Lambda=\{\neg p,\neg\Box p,\top\}.
\]
The predicate \lean{IsRelativeMCS} is extension-maximality inside a specified
finite closure. It does not use the global predicate
\lean{MaximalConsistentIn}. A one-world reflexive frame with \(p\) true
satisfies \(\Gamma\). A two-world frame with total accessibility and \(p\)
true at exactly one world satisfies \(\Delta\) at that world: \(p\) holds
there, but \(\Box p\) fails at the other world. A one-world reflexive frame
with \(p\) false satisfies \(\Lambda\). Soundness therefore proves consistency.
Inside \(C\), every omitted formula is either \(\bot\) or the negation of a
formula already present, so adjoining it gives inconsistency; this proves
relative extension-maximality.

\begin{proposition}[Raw finite-closure nontransitivity]
There are a six-element subformula closure \(C\) and relative maximal
consistent sets \(\Gamma,\Delta,\Lambda\) such that
\(R_{\mathrm{can}}\Gamma\Delta\) and \(R_{\mathrm{can}}\Delta\Lambda\), but
\(R_{\mathrm{can}}\Gamma\Lambda\) fails.
\end{proposition}

\begin{lstlisting}[style=lean]
theorem six_formula_counterexample :
    ∃ (C : Finset (ModalFormula Unit)) (Γ Δ Λ : Set (ModalFormula Unit)),
      C.card = 6 ∧ IsRelativeMCS C Γ ∧ IsRelativeMCS C Δ ∧ IsRelativeMCS C Λ ∧
        R_can Γ Δ ∧ R_can Δ Λ ∧ ¬ R_can Γ Λ
\end{lstlisting}

\begin{proof}
The only positive boxed member of \(\Gamma\) is \(\Box p\), and
\(p\in\Delta\); hence \(R_{\mathrm{can}}\Gamma\Delta\). There is no positive
boxed member of \(\Delta\), so \(R_{\mathrm{can}}\Delta\Lambda\) holds
vacuously. The composite fails because \(\Box p\in\Gamma\) but
\(p\notin\Lambda\). Consistency of the three sets follows from their explicit
models, and relative maximality follows by checking every one-point extension
inside \(C\). Thus all the required hypotheses hold.
\end{proof}

\begin{remark}[Formalization in Lean 4]
The existential result is \lean{six_formula_counterexample}; its frame-level
form is \lean{rawSixClosureFrame_not_transitive}.
\end{remark}

The missing intermediate is informative: \(\Gamma\vdash\Box\Box p\), yet
\(\Box\Box p\notin C\) and \(\Box\Box p\notin\Gamma\). The declarations
\lean{Gamma_derives_boxbox}, \lean{boxbox_not_mem_Gamma}, and
\lean{boxbox_not_mem_sixClosure} isolate precisely this gap. By contrast,
\lean{global_canonical_transitivity} and
\lean{rooted_filtration_transitivity} are proved, so the example is not a
counterexample to the global construction used above.

\subsection{The six-world frame and absence of finite joins}

A second, distinct counterexample addresses the pre-lattice hypothesis needed
by control simulation. The finite frame \lean{sixFrame} is S4.2 by
\lean{sixFrame_isS42}, but the two middle lower worlds have no least upper
bound.

\begin{proposition}[A six-world S4.2 frame without finite joins]
On \(W=\{0,1,2,3,4,5\}\), define
\[
  xRy\quad\Longleftrightarrow\quad x=0\ \lor\ x=y\ \lor\ y=5\ \lor\
  ((x=1\lor x=2)\land(y=3\lor y=4)).
\]
With the constantly false atomic valuation, this frame is S4.2, but it admits
no finite-join preorder.
\end{proposition}

\begin{lstlisting}[style=lean]
public theorem sixFrame_no_finiteJoinPreOrder :
    IsEmpty (FiniteJoinPreOrder sixFrame)
\end{lstlisting}

\begin{proof}
Let \(j\) be a putative join of the lower worlds \(1\) and \(2\). The two
join inequalities give \(1,2\leq j\), together with \(j\leq3\) and \(j\leq4\),
because \(3\) and \(4\) are upper bounds of \(\{1,2\}\). Direct inspection of
the six worlds shows that their common upper bounds are \(3,4,5\), but \(3\)
and \(4\) are incomparable and \(5\) is below neither of them. No such \(j\)
exists.
\end{proof}

\begin{remark}[Formalization in Lean 4]
The emptiness statement is \lean{sixFrame_no_finiteJoinPreOrder}; the finite
case split is discharged by the \lean{fin_cases} tactic. Thus finite S4.2
completeness alone cannot supply the finite joins required by the control
simulation.
\end{remark}

\subsection{Rooted baled pre-trees and covers in \leanmodule{S42Unraveling}}

The structural definition retains the root and a largest bale/cluster. Outside
that cluster, predecessors are linearly ordered.

\begin{lstlisting}[style=lean]
structure RootedBaledPreTree (F : ModalFrame W α) : Type u where
  root : W
  bale : W
  refl : IsReflexive F
  trans : IsTransitive F
  root_le : ∀ w, F.R root w
  le_bale : ∀ w, F.R w bale
  predecessors_linear : ∀ {z : W}, ¬ SameCluster F bale z →
    ∀ {x y : W}, F.R x z → F.R y z → F.R x y ∨ F.R y x
\end{lstlisting}

The cover interface records finite joins and a surjective bounded morphism,
not merely an abstract bijection of worlds.

\begin{lstlisting}[style=lean]
structure FinitePreLatticeCover {W α : Type u}
    (F : ModalFrame W α) : Type (u + 1) where
  World : Type u
  frame : ModalFrame World α
  finite : Finite World
  isS42 : IsS42Frame frame
  joins : FiniteJoinPreOrder frame
  pmorphism : ModalPMorphism frame F
\end{lstlisting}

\begin{theorem}[Finite rooted pre-lattice cover]
Every finite rooted S4.2 frame admits a finite pre-lattice cover, built from
an explicit rooted baled pre-tree and equipped with a surjective bounded
morphism preserving and reflecting truth.
\end{theorem}

\begin{lstlisting}[style=lean]
noncomputable def finitePreLatticeCover {W α : Type u} (F : ModalFrame W α)
    [Finite W] (hF : IsS42Frame F) {r : W} (hr : IsRootedAt F r) :
    FinitePreLatticeCover F
\end{lstlisting}

\begin{proof}[Construction of the simple-path cover]
Choose a world \(b\) above every world, using rootedness, directedness and
finiteness, and quotient the frame to its clusters. A non-top copy consists of
a world \(w\) outside the bale cluster together with a nodup chain of clusters
from the root cluster to the cluster of \(w\). Each world in the bale cluster
has one terminal copy. Order non-top copies by path prefix, place all of them
below every terminal copy, and use the original cluster relation inside the
bale.

Let \(\pi\) send a copy to its underlying world. Atomic agreement is immediate.
Forth follows by comparing path endpoints. For back, either take a terminal
copy, retain the current path when the successor is in the same cluster, or
append the successor cluster; the nodup and chain conditions are preserved.
Rootedness makes \(\pi\) surjective, and induction on formulas proves that
\(\pi\) preserves and reflects truth.

Path prefixes give predecessor linearity below the bale. The empty join is the
root. If a nonempty finite family has an upper bound outside the bale cluster,
predecessor linearity makes the family pairwise comparable, so its largest
member is the join. Otherwise the bale is the join. Hence the
cover is a finite S4.2 pre-lattice, and \(\pi\) is the required surjective
bounded morphism.
\end{proof}

\begin{remark}[Formalization in Lean 4]
The construction is \lean{SimplePaths.baledPreTree}, with projection
\lean{SimplePaths.pmorphism} and packaged cover
\lean{finitePreLatticeCover}. It is noncomputable and uses choice in the
selection of representatives and joins. In particular, it is not presented as
a proof free of \lean{Classical.choice}.
\end{remark}

The consumer interface is discharged directly:
\begin{lstlisting}[style=lean]
theorem finitePreLatticeUnravelingReduction :
    S42Integration.FinitePreLatticeUnravelingReduction.{u}
\end{lstlisting}

Generated-subframe restriction supplies rooted countermodels for completeness.
The construction is a documented simple-path variant, not a claim of literal
node-for-node reproduction of the inclusion-maximal-chain description in the
paper proof. This qualification is part of the formal statement, not a hidden
simplification of its content.

\subsection{A worked ten-world finite-control cover}
\label{sec:worked-control}

\begin{example}[The ten-world cover of the six-world obstruction]
Recall \lean{sixFrame}, with root \(0\), incomparable lower worlds \(1,2\),
incomparable upper worlds \(3,4\), and top \(5\). Its relation is
\[
  xRy\quad\Longleftrightarrow\quad
  x=0\ \text{or}\ x=y\ \text{or}\ y=5\ \text{or}\
  (x\in\{1,2\}\ \text{and}\ y\in\{3,4\}).
\]
All clusters are singletons, and we choose the bale \(5\). Since \(0\) accesses
every world, \([0,w]\) is always a path. The path copies are therefore
\[
\begin{array}{c|c|c}
\text{original world} & \text{paths from \(0\)} & \text{number}\\ \hline
0 & [0] & 1\\
1 & [0,1] & 1\\
2 & [0,2] & 1\\
3 & [0,3],\ [0,1,3],\ [0,2,3] & 3\\
4 & [0,4],\ [0,1,4],\ [0,2,4] & 3
\end{array}
\]
together with the single bale copy of \(5\): ten worlds in total.

Paths are ordered by prefix and all path copies precede the bale. Projection
to the last world is surjective, because \([0,w]\) covers every \(w\). Prefixes
give forth; appending the successor cluster gives back, with the bale handling
successors in its cluster. Truth is therefore preserved and reflected. The
copies of \(1\) and \(2\) have no common path extension, so their join is the
bale. More generally, comparable paths have their longer path as join, while
an incomparable family has the bale as join. This explicit calculation shows
how the missing join of \(\{1,2\}\) is repaired without changing the original
truth assignment.
\end{example}

\begin{example}[One FSS2 button and one shifted GCH switch]
Let \(B_0=\)\lean{fss2Sentence 0}, expressing
\(\aleph_2^L\hookrightarrow\mathcal P(\aleph_0^L)\), and let
\(S_0=\)\lean{shiftedSwitch 0}, expressing current GCH at
\(\aleph_{\omega+1}\) and its successor. Work with the active family of size
one. At a root satisfying \(V=L\), \(B_0\) is false. The following four forcing
states are obtained by the finite-local control sequence:
\[
\begin{array}{c|c|c|c}
\text{state} & \text{operation} & B_0 & S_0\\ \hline
w_0 & \text{set the active switch to false} & \mathsf{false} & \mathsf{false}\\
w_1 & \text{push the active FSS2 button} & \mathsf{true} & \mathsf{false}\\
w_2 & \text{set the active switch to true} & \mathsf{true} & \mathsf{true}\\
w_3 & \text{set the active switch to false} & \mathsf{true} & \mathsf{false}
\end{array}
\]
The first operation reflects all active buttons, so \(B_0\) remains false.
The push presses \(B_0\) and then restores the old active switch pattern, so
\(S_0\) remains false. The two switch operations reflect every active button,
so \(B_0\) remains true throughout. General two-step iteration composes the
extensions. Thus the Kripke valuations
\[
  (\mathsf{false},\mathsf{false})\longrightarrow
  (\mathsf{true},\mathsf{false})\longrightarrow
  (\mathsf{true},\mathsf{true})\longrightarrow
  (\mathsf{true},\mathsf{false})
\]
are realized by actual forcing sentences, with persistence of the button and
reversibility of the switch made explicit. Larger finite covers use the same
construction with finitely many additional coordinates.
\end{example}

\begin{remark}[Formalization in Lean 4]
The example uses the following declarations:
\begin{itemize}[leftmargin=1.5em,itemsep=0pt,parsep=0pt,topsep=2pt]
  \item \lean{RootedFiniteLocalSentenceControlSequence}, whose push restores
  the old active switch pattern;
  \item \lean{RootedFiniteLocalSentenceControlSequence.ofRawAndFlips};
  \item \lean{rootedFSS2Flips};
  \item \lean{ZFCForcingIteration.General.two_step_iteration_trans}.
\end{itemize}
\end{remark}
\subsection{Relativized ZFC models in \leanmodule{ZFCForcingHL}}
\label{sec:zfc-ergodic}

The model interface is built from formula-internal ZFC operations. Separation
and Replacement use genuine \(\{\in\}\)-syntax; power set is relativized to
the carrier; choice and foundation are internal \cite{Jech}.

\begin{lstlisting}[style=lean]
structure ZFCTransModel : Type (u + 1) where
  carrier : Set ZFSet.{u}
  transitive : ∀ {x y : ZFSet.{u}}, x ∈ carrier → y ∈ x → y ∈ carrier
  omega_mem : ZFSet.omega ∈ carrier
  pair_mem : ∀ {a b : ZFSet.{u}}, a ∈ carrier → b ∈ carrier →
    ({a, b} : ZFSet.{u}) ∈ carrier
  union_mem : ∀ {a : ZFSet.{u}}, a ∈ carrier → a.sUnion ∈ carrier
  sep_mem : InternalSeparation carrier
  powerset_mem : ∀ {x : ZFSet.{u}}, x ∈ carrier → ∃ p ∈ carrier,
    ∀ z : ZFSet.{u}, z ∈ p ↔ z ∈ carrier ∧ z ⊆ x
  replacement : InternalReplacement carrier
  choice : InternalChoice carrier
  foundation : InternalFoundation carrier
\end{lstlisting}

This is the decisive correction to the older ambient interface. In the latter,
ambient power-set closure placed every real in the carrier, external
Replacement forced every name valuation to remain in the ground model, and
\lean{IsInternalOmega1} degenerated to \(\varnothing\). The declarations
\lean{ForcingModalHLAudit.not_addsReal},
\lean{ForcingModalHL.Audit.not_countable_carrier}, and
\lean{ForcingModalHLAudit.not_CH_internal} are concrete negative results about
that older interface, not conjectures about the new one. The relativized model
supports countable CTMs and nonidentity generic extensions.

\subsection{\leanmodule{PNameGenericExtension} and ZFC closure}

Forcing accessibility is existential but substantive: it requires an internal
poset, a generic filter and a packaged extension.

\begin{lstlisting}[style=lean]
def ForcingExtends (M N : ZFCTransModel.{u}) : Prop :=
  ∃ (ℙ : ForcingPoset M) (G : Set ZFSet.{u})
    (E : PNameGenericExtension ℙ G), N = E.toZFCTransModel
\end{lstlisting}

Carrier inclusion follows from the package by
\lean{ForcingExtends.carrier_subset}. The relation is not mere inclusion and
is not \texttt{True}. The packaged model has an explicit abbreviation and an
immediate extension theorem:

\begin{lstlisting}[style=lean]
abbrev mgModel (E : PNameGenericExtension ℙ G) : ZFCTransModel.{u} :=
  E.toZFCTransModel

theorem forcingExtends_mgModel (E : PNameGenericExtension ℙ G) :
    ForcingExtends M (mgModel E) :=
  ⟨ℙ, G, E, rfl⟩
\end{lstlisting}

The uniform forcing theorem is available for every ground model and internal
poset:
\begin{lstlisting}[style=lean]
theorem ZFCForcingIntegration.forcingTheoremHolds (ℙ : ForcingPoset M) :
    ForcingTheoremHolds ℙ
\end{lstlisting}

Its interface combines the truth theorem and uniform definability; it does
not assert generic existence or switchhood. The separate
\lean{ChoiceAssembly.pNameGenericExtension} assembles the packaged extension
under \lean{NameClosed} and actual genericity, with internal choice and the
canonical check-name graphs. Separation, union, Replacement, power set and
choice in \(M[G]\) are proved from the uniform representation and internal
recursion. In particular, \lean{NeemanReplacement.internalReplacement_of_uniformBinary}
and \lean{InternalRecursion.internal_recursion_exists_unique} support the ZFC
closure theorem rather than a mere truth-of-forced-formulas statement.

\subsection{First-order forcing syntax in \leanmodule{ForcingModalHL}}

\leanfile{ForcingModalHL.lean} defines \lean{SetSentence} as an actual
first-order sentence in the membership language, not a predicate
\(M\mapsto\mathrm{Prop}\). \lean{carrierStructure} and \lean{RealizeIn}
interpret it on a carrier. \lean{ForcingBoxSyntax} carries the substantive
correctness field \lean{box_correct}. Under that premise,
\lean{realize_forceTranslation} is faithful and \lean{realize_forceDiaSyntax}
proves the correctness of the syntactic diamond \(\neg\Box\neg\varphi\).

The modal laws are deliberately parameterized. \lean{forceBox_T} uses
reflexivity, \lean{forceBox_four} uses two-step transitivity,
\lean{forceBox_two} uses directedness, and \lean{forcing_s42_soundness} uses
the bundled \lean{ForcingFrameLaws}. These are conditional interfaces [C], not
unproved instances. Their concrete CTM implementations are addressed in
Section~\ref{sec:woodin}.

\subsection{Bernoulli trajectories in \leanmodule{ForcingErgodicHL}}

The ergodic development uses symbolic trajectories \(\mathbb N\to A\), with
one-sided shift, finite observations, cylinders and a Bernoulli product
measure. \lean{measurable_shift} proves measurability;
\lean{measurableSet_cylinder} proves measurability of finite cylinders;
\lean{bernoulliMeasure_cylinder} gives the exact product formula;
\lean{bernoulliMeasure_fullSupport} derives full support from positive
weights; and \lean{measurePreserving_shift_bernoulliMeasure} proves shift
invariance.

\begin{theorem}[Ergodicity of the Bernoulli shift]
The Bernoulli shift is ergodic.
\end{theorem}

\begin{lstlisting}[style=lean]
theorem ForcingErgodicHL.ergodic_shift_bernoulliMeasure
    {A : Type u} [MeasurableSpace A] (p : PMF A) :
    Ergodic shift (bernoulliMeasure p)
\end{lstlisting}

\begin{proof}
Every strictly invariant measurable set belongs to the tail
\(\sigma\)-algebra. The product measure makes the coordinate
\(\sigma\)-algebras independent, so Kolmogorov's zero--one law assigns measure
zero or one to every such event. Together with preservation of the product
measure by the one-sided shift, this is precisely ergodicity.
\end{proof}

\begin{remark}[Formalization in Lean 4]
The tail argument uses \leanlong{measurableSet_tail_of_invariant} and
\leanlong{bernoulliMeasure_invariant_eq_zero_or_one}; no nondegeneracy hypothesis
on the Bernoulli weights is required.
\end{remark}

For frequencies, \lean{prefixFreq} and \lean{HasFrequency} are defined on
finite prefixes. \lean{ae_limit_frequency_exists_iid} proves almost-sure
existence of the limiting frequency, equal to the indicator integral, using
\lean{ProbabilityTheory.strong_law_ae_real}: pairwise independence, identical
distribution and integrability are established explicitly. Eventual buttons
have frequency one by \lean{asymptotic_button_frequency_independent_on}.

\subsection{Symbolic switch weight dependence in \leanmodule{ForcingErgodicHL}}

\begin{theorem}[Full nondegenerate symbolic switch]
For every \(0<p<1\), there is a probability measure on
\(\mathbb N\to\mathrm{Bool}\) with full support on symbolic cylinders,
preserved and ergodic under the shift, such that the event \texttt{true} has
almost-sure limiting frequency \(p\).
\end{theorem}

\begin{lstlisting}[style=lean]
theorem pure_switch_weight_dependence_bool {p : ℝ} (hp0 : 0 < p) (hp1 : p < 1) :
    ∃ μ : Measure (ℕ → Bool), IsProbabilityMeasure μ ∧
      ForcingErgodicHL.FullSupport μ ∧
      MeasurePreserving ForcingErgodicHL.shift μ μ ∧
      Ergodic ForcingErgodicHL.shift μ ∧
      ∀ᵐ ω ∂μ, HasFrequency (fun b : Bool => b = true) ω p
\end{lstlisting}

\begin{proof}
Let \(\mu\) be the product of countably many Boolean Bernoulli measures with
weight \(p\) on \texttt{true}. Since \(0<p<1\), every finite cylinder has
positive measure, so \(\mu\) has full support. The product measure is shift
invariant, and Kolmogorov's zero--one law makes the shift ergodic. Finally,
the strong law of large numbers applied to the coordinate indicators of
\texttt{true} gives almost-sure limiting frequency \(p\).
\end{proof}

\begin{remark}[Formalization in Lean 4]
The witness is \lean{boolTrajectoryMeasure q hq}, where \(q\) is \(p\) viewed
as a nonnegative real and \(hq:q\le1\). Its frequency theorem is
\lean{boolTrajectoryMeasure_true_frequency q hq}.
\end{remark}

This gives a quantitative distinction: an eventual button has frequency one,
whereas a pure symbolic switch can be assigned any intermediate weight
\(0<p<1\). It is not yet a forcing/CH theorem. The current trajectories are
symbolic, and \texttt{true} is not identified with CH. Constructing actual CTM
forcing trajectories with the required Bernoulli pushforward, stationary
Markov dynamics, arbitrary Birkhoff convergence and a faithful CH event remains
outside the completed Hamkins--L\"owe release. The declaration
\lean{ae_limit_frequency_exists_of_birkhoff} is only a conditional interface,
not the arbitrary-ergodic theorem.
\section{Box-Soundness, Iterations, and Woodin Non-Amalgamation}
\label{sec:woodin}

\subsection{Woodin non-amalgamation in \leanmodule{ZFCCohenLevy}}

Non-amalgamation is a statement about forcing relations, not about propositional
formulas. Two sibling extensions have no common further forcing extension:

\begin{lstlisting}[style=lean]
def NonAmalgamatingPair (M N K : ZFCTransModel.{u}) : Prop :=
  ForcingExtends M N ∧ ForcingExtends M K ∧ ¬ ForcingAmalgamation N K
\end{lstlisting}

\begin{theorem}[Woodin non-amalgamation]
Every countable transitive ZFC model has two forcing extensions with no common
further forcing extension.
\end{theorem}

\begin{lstlisting}[style=lean]
theorem Woodin.OrderType.exists_nonAmalgamatingPair
    (M : ZFCTransModel.{u}) (hM : M.carrier.Countable) :
    ∃ N K : ZFCTransModel.{u}, NonAmalgamatingPair M N K
\end{lstlisting}

\begin{proof}[Proof mechanism]
Choose an internal pairing injection
\(\omega\times\omega\hookrightarrow\omega\). Countability of the ground model
\(M\) supplies a relation on \(\omega\) whose order type is the ordinal height
\(\operatorname{Ord}^{M}\); its characteristic stream is the forbidden real.
If this real belonged to a transitive model with the same ordinals and pairing
code, internal reconstruction of its order type would place
\(\operatorname{Ord}^{M}\) in that model, a contradiction.

Woodin's two alternating Cohen constructions produce genuine generic
extensions whose two reals decode every coordinate of a prescribed stream;
choose that stream to code the forbidden real. Suppose a common further
forcing extension \(L\) existed. Internal decoding would then put the
forbidden real in \(L\). Generic extensions preserve ordinals and the ground
pairing graph, so the order-type contradiction applies in \(L\).
\end{proof}

\begin{remark}[Formalization in Lean 4]
The completed non-amalgamation theorem is
\lean{Woodin.OrderType.exists_nonAmalgamatingPair}.
\end{remark}

Consequently \lean{not_genericExtensionDirected} refutes the literal universal
directedness law. The frame statement is equally explicit:

\begin{proposition}[The literal forcing frame is not S4.2]
For every countable transitive ZFC model \(M\) and every external predicate
valuation, the frame of transitive ZFC models ordered by genuine forcing
extension is not S4.2. Whenever the CTM carrier is nonempty, as witnessed by
\(M\), the same failure holds on the countable-CTM frame and on every
first-order sentence-valued specialization.
\end{proposition}

\begin{lstlisting}[style=lean]
theorem ZFCCohenLevy.FrameS42Audit.forcingFrame_notS42
    {α : Type (u + 1)}
    (V : α → ZFCTransModel.{u} → Prop) (M : ZFCTransModel.{u})
    (hM : M.carrier.Countable) : ¬ IsS42Frame (forcingFrame V)
\end{lstlisting}

\begin{proof}
If the literal frame were S4.2, directedness would produce a common further
forcing extension of the two Woodin branches. This contradicts their
non-amalgamation. Countability of every forcing extension in the construction
means that the same contradiction remains after restriction to CTMs, including
the restriction induced by any fixed sentence valuation.
\end{proof}

\begin{remark}[Formalization in Lean 4]
The countable and sentence-valued specializations are
\lean{ctmForcingFrame_notS42} and \lean{sentenceForcingFrame_notS42}.
\end{remark}

The external-valuation consequence is stronger than a frame-property remark.
For a Woodin pair \(N,K\) over \(M\), choose the valuation
\(V(a,L):=\operatorname{ForcingExtends}(N,L.1)\). Then \(\Diamond\Box a\) holds at \(M\)
via \(N\). If \(.2\) were externally valid, its \(\Box\Diamond a\) consequent
would first hold at \(M\); applying that box to \(K\) would give
\(\Diamond a\) at \(K\), hence a common extension of \(N\) and \(K\), a
contradiction. This is \lean{ax2_not_externalForcingValid};
\lean{hamkins_lowe_external_validity_mismatch} packages the resulting S4.2
theorem that fails under unrestricted external validity. The final rooted
theorem therefore does not use \lean{ExternalForcingValid}.

\subsection{Concrete forcing-box syntax in \leanmodule{HamkinsLoweUnconditional}}

The positive \(.2\) theorem starts with an implemented syntax, not with the
false directedness principle. The interface \lean{CTMForcingBoxSyntax} requires
a set-sentence-valued box whose realization is equivalent to truth in every
forcing extension. The constructor
\lean{HamkinsLoweUnconditional.BoxSyntax.ctmForcingBoxSyntax} supplies it:

\begin{lstlisting}[style=lean]
noncomputable def ctmForcingBoxSyntax : CTMForcingBoxSyntax.{u} where
  box := forcingBoxSentence.{u}
  box_correct := ctm_forcingBoxSentence_correct
\end{lstlisting}

The formula \lean{forcingBoxSentence} is closed first-order syntax. The theorem
\lean{ctm_forcingBoxSentence_correct} proves its correctness. It identifies
realization with truth at the top condition of every internal poset, and hence
with truth in all CTM forcing extensions. The target scheme is the
sentence-modal \lean{CTMFirstOrderForcingTwoLaw}:
\[
  \Diamond\Box\varphi\Rightarrow\Box\Diamond\varphi.
\]

\subsection{Ground--ground products and sentence-modal \texorpdfstring{\(.2\)}{.2}}

The product development computes the product carrier exactly as the two-step
carrier:

\begin{lstlisting}[style=lean]
theorem product_extension_eq_twoStep {M : ZFCTransModel.{u}}
    {P Q : ForcingPoset M} {G H : Set ZFSet.{u}}
    (E : PNameGenericExtension P G)
    (F : PNameGenericExtension (liftPoset E.ext_toModel Q) H) :
    (productGenericExtension E F).toZFCTransModel = F.toZFCTransModel
\end{lstlisting}

\begin{theorem}[Sentence-modal \(.2\)]
For every correct CTM forcing-box syntax \(B\), the sentence-modal \(.2\) law
holds.
\end{theorem}

\begin{lstlisting}[style=lean]
theorem HamkinsLoweUnconditional.ctmForcingTwoLaw_of_boxSyntax
    (B : CTMForcingBoxSyntax.{u}) : CTMFirstOrderForcingTwoLaw.{u} :=
  ctmForcingTwoLaw_of_productProjection B
    ProductProjection.groundGroundProductProjection
\end{lstlisting}

\begin{proof}[Proof mechanism]
Assume \(\Diamond\Box\varphi\) at \(M\), choose an extension \(N\) satisfying
\(\Box\varphi\), and let \(K\) be an arbitrary second branch over \(M\).
Unpack the two extensions by \((P,G)\) and \((Q,H)\), and use the forcing
theorem to choose \(p\in G\) forcing the translated box sentence. Over \(K\),
choose a fresh \(P\)-generic \(J\) containing \(p\), with the required ground
and lifted genericity; no mutual genericity of the original \(G\) and \(H\) is
assumed.

Product truth first supplies genericity of the ordered ground--ground product
\((H,J)\). The product-swap theorem turns this into genericity of \((J,H)\);
only then does the ground--ground projection theorem make \(H\) generic over
the first-stage extension by \(J\). Form the product model \(L\). The
initial-stage product theorem places \(L\) above \(M[J]\), and the
swapped-product equality places it above \(K\), without amalgamating the
original branches \(N,K\). The product--two-step carrier equality identifies
its elements with values of names in the composite iteration.

Since \(p\in J\), the fresh first-stage model satisfies the translated box
sentence; its extension \(L\) therefore satisfies \(\varphi\). As \(K\) was
arbitrary, this proves \(\Box\Diamond\varphi\) at \(M\). The argument constructs
a fresh product rather than amalgamating the two originally given branches.
\end{proof}

\begin{remark}[Formalization in Lean 4]
The central product lemmas are:
\begin{itemize}[leftmargin=1.5em,itemsep=0pt,parsep=0pt,topsep=2pt]
  \item \lean{groundGroundProductProjection};
  \item \lean{product_extension_eq_twoStep};
  \item \lean{ZFCForcingIteration.ProductSwap.productExtension_swap_eq};
  \item \leanlong{ZFCForcingIteration.ProductCarrier.forcingExtends_initialStage_product}.
\end{itemize}
The last two identify the product model above the second branch and above the
fresh first-stage model, respectively.
\end{remark}

Applying this theorem to \lean{BoxSyntax.ctmForcingBoxSyntax} gives the concrete
closed CTM \(.2\) term. The wrapper over an arbitrary correct box is
appropriately marked [C] in the inventory; the concrete application is [P].

\subsection{Two-step iteration in \leanmodule{ZFCForcingIteration.General}}

Ground--ground composition is a special case in which the second poset is a
lift of a ground-model poset:
\lean{ground_two_step_iteration_trans}. Fully general arbitrary two-step
composition is proved later in \leanfile{HamkinsLoweMain.lean}:

\begin{theorem}[General two-step iteration]
Let \(M\) be a countable transitive ZFC model. If \(N\) is a forcing extension
of \(M\) and \(K\) is a forcing extension of \(N\), then \(K\) is a forcing
extension of \(M\).
\end{theorem}

\begin{lstlisting}[style=lean]
theorem ZFCForcingIteration.General.two_step_iteration_trans
    {M N K : ZFCTransModel.{u}}
    (hM : M.carrier.Countable) (hMN : ForcingExtends M N)
    (hNK : ForcingExtends N K) : ForcingExtends M K
\end{lstlisting}

\begin{proof}
From \(hMN\) and \(hNK\), obtain a first poset/filter and an arbitrary second
poset/filter. Conditions of the composite poset pair a first-stage condition
with a name for a second-stage condition, ordered by the usual iterated
extension order. The composite filter meets every dense set: project a dense
set to its first component, then use the second-stage dense set determined by
the resulting generic. Evaluation of names gives both original filters back,
so the carrier generated by the composite filter is exactly the final two-step
carrier. Hence the composition of the two forcing relations is itself a
forcing extension.
\end{proof}

\begin{remark}[Formalization in Lean 4]
The composite is \lean{TwoStepData.twoStepPoset}; genericity and carrier
identification are \lean{TwoStepData.twoStepFilter_generic} and
\lean{TwoStepData.genericExtension_eq_final}.
\end{remark}

This is a genuine \(\mathbb P*\dot{\mathbb Q}\) construction, not merely the
ground-lift special case. It yields
\lean{sentenceForcingFrame_isTransitive}: every CTM sentence-forcing frame is
transitive. Together with the concrete \(.2\) law, it supplies the semantic
soundness ingredients for the rooted control assembly.
\section{Internal Constructibility and Pointwise Condensation}
\label{sec:arithmetic}

\subsection{Finite coded satisfaction in \leanmodule{ZFCSatisfactionAndSquares}}

The satisfaction layer represents raw formulas, tuples, assignments and their
realization by internal sets. \lean{rawCode_injective} and the arithmetic
formula codes make syntactic equality decidable inside the model.
\lean{CodedSatisfaction W c t x} says that a tuple is well formed and that
every coded formula/assignment pair has the intended realization at \(x\).

\begin{definition}[Uniform satisfaction formula]
A uniform satisfaction formula is one genuine \lean{FreeFormula 0 4} whose
realization at every model and every quadruple \(W,c,t,x\) is exactly coded
satisfaction.
\end{definition}

\begin{lstlisting}[style=lean]
def UniformSatisfactionFormula : Prop :=
  ∃ ψ : FreeFormula 0 4, ∀ (M : ZFCTransModel.{u})
    (W c t x : M.carrier),
      FreeRealize ψ (fun i => Fin.elim0 i) ![W, c, t, x] ↔
        CodedSatisfaction W.1 c.1 t.1 x.1
\end{lstlisting}

\begin{theorem}[Uniform first-order coded satisfaction]
A uniform satisfaction formula exists without any satisfaction axiom.
\end{theorem}

\begin{lstlisting}[style=lean]
theorem SatisfactionExtraction.uniformSatisfactionFormula :
    UniformSatisfactionFormula.{u}
\end{lstlisting}

\begin{proof}
For each formula, form the finite list of its subformula sections and record
their arities and satisfaction sets. These data are finite internal sets. By
induction on the formula, membership in the root section is equivalent to
coded realization: the induction steps are exactly the clauses for falsum,
equality, membership, implication and universal quantification.

A good certificate therefore exists if and only if coded realization holds.
The root formula asserts the existence of such a certificate together with its
root entry and guarded root value. Its realization is consequently equivalent
to coded satisfaction at the given tuple, uniformly in the model and in the
four coded inputs. No appeal to Gödel incompleteness or Tarski undefinability
is needed.
\end{proof}

\begin{remark}[Formalization in Lean 4]
The first-order root is \lean{RootSyntax.tarskiCertificateRootFormula}, and
\lean{uniformSatisfactionFormula_of_internalCertificateRoot} converts its
correctness theorem into \lean{UniformSatisfactionFormula}.
\end{remark}

The closed sentence
\lean{SatisfactionExtraction.V_eq_L_sentence} is then obtained by the
constructibility syntax:
\begin{lstlisting}[style=lean]
noncomputable def V_eq_L_sentence : ForcingModalHL.SetSentence :=
  ZFCConstructibility.V_eq_L_of_satisfaction uniformSatisfactionFormula.{u}
\end{lstlisting}

\begin{proposition}[Exact realization of \(V=L\)]
For every CTM \(M\), realization of the closed \(V=L\) sentence is equivalent
to semantic \(V=L\) on \(M\).
\end{proposition}

\begin{lstlisting}[style=lean]
theorem ctmRealize_V_eq_L_sentence (M : CTM.{u}) :
    CTMRealizeIn M V_eq_L_sentence.{u} ↔ VEqualsL M.1
\end{lstlisting}

This is the export used by the main theorem, not an older constructor taking a
satisfaction formula as an extra premise.

\subsection{Canonical constructible levels in \leanmodule{ZFCConstructibility}}

Canonical levels \lean{canonicalLLevel} are unique by
\lean{lHierarchyApprox_exists_unique}. Their membership and definable-over
semantics use the same certified satisfaction formula. Canonical levels are
absolute between nested transitive models and along forcing extensions:

\begin{proposition}[Canonical-level absoluteness]
Let \(M\subseteq N\) be transitive ZFC models and let \(\alpha\in M\) be an
ordinal. Then \(L^M_\alpha=L^N_\alpha\). In particular, this identity holds
when \(N\) is a forcing extension of \(M\).
\end{proposition}

\begin{lstlisting}[style=lean]
theorem canonicalLLevel_forcingExtends_eq {M N : ZFCTransModel.{u}}
    (h : ForcingExtends M N) (α : M.carrier)
    (hαord : ZFSet.IsOrdinal α.1) :
    canonicalLLevel (M := M) α hαord =
      canonicalLLevel (M := N) ⟨α.1, h.carrier_subset α.2⟩ hαord
\end{lstlisting}

\begin{proof}
Bounded formulas and finite hierarchy steps are absolute between transitive
models. Thus a canonical hierarchy approximant computed in the ground model
remains a hierarchy approximant in the forcing extension, with the same
entries. Since the canonical approximant is unique, the level computed in the
ground model and the level computed in the extension must be identical. This
supplies the absoluteness used by FSS2 syntax and pointwise condensation.
\end{proof}

\subsection{Internal Hessenberg square codes in \leanmodule{HamkinsLoweFinal}}

The arithmetic layer constructs internal injections, not external cardinal
comparisons. At current-cardinal representatives, the canonical square code
has the following exact form:
\begin{lstlisting}[style=lean]
theorem internalInj_square_currentLAlephCardinal
    (M : ZFCTransModel.{u}) (n : ℕ) :
    InternalInj M
      (ZFSet.prod (currentLAlephCardinal M n).1
        (currentLAlephCardinal M n).1)
      (currentLAlephCardinal M n).1
\end{lstlisting}

\begin{proposition}[Hessenberg recursion at every finite stage]
Let \(\kappa_n\) be the current-cardinality representative of the canonical
constructible aleph at stage \(n\). For every finite \(n\), there is an
internal square code \(\kappa_n\times\kappa_n\hookrightarrow\kappa_n\).
\end{proposition}

\begin{proof}
At stage zero use the standard internal pairing injection
\(\omega\times\omega\hookrightarrow\omega\). At a successor, order pairs
max-lexicographically and define the least fresh code by recursion. A
predecessor of \((c,d)\) lies below \((\max(c,d)+1)^2\); the resulting square
is mapped into the preceding cardinal and then into it by the induction
hypothesis. Injectivity follows from the least-fresh recursion. Every graph
and bound is constructed internally, without an ambient cardinality
comparison.

For the current representative, transport the canonical square along the
internal bijection between the current cardinal and the canonical aleph: first
map into the canonical square using the inverse bijection, then return along
the forward bijection. Above \(\aleph_\omega\), the zero case uses Hartogs
cofinality rather than regularity; successors use the square/regularity
argument. No regularity assertion is needed at the singular base.
\end{proof}

\begin{remark}[Formalization in Lean 4]
The recursive ingredients are \lean{internalInj_internalHartogsBase_square}
and \lean{internalInj_successorSquare}; the displayed current-cardinal export
is \lean{internalInj_square_currentLAlephCardinal}.
\end{remark}

These square and product codes are used for successor-cardinal arithmetic,
small-subset bounds, covers and normalized-name counting throughout the final
module.

\subsection{Pointwise condensation in \leanmodule{SwarmM1.PointwiseCondensation}}

The principal condensation statement concerns the image of a canonical level
under an elementary Mostowski collapse. The exact declaration makes the hull
and hierarchy premises visible:

\begin{lstlisting}[style=lean]
theorem collapse_canonicalLLevel
    {M : ZFCTransModel.{u}} {V X δ f : ZFSet.{u}} {hV : V ∈ M.carrier}
    (S : ElementaryHullWitness M hV X) (hVtrans : V.IsTransitive)
    (hVpair : ∀ {x y : ZFSet.{u}}, x ∈ V → y ∈ V → ({x, y} : ZFSet.{u}) ∈ V)
    (hVclosed : DefinableClosed V) (hδ : δ ∈ hull S) (hfH : f ∈ hull S)
    (hf : IsLHierarchyApprox M ⟨δ, M.transitive hV (hull_subset S hδ)⟩
      ⟨f, M.transitive hV (hull_subset S hfH)⟩)
    (βc : M.carrier) (hβord : ZFSet.IsOrdinal βc.1)
    (hβH : βc.1 ∈ hull S) (hlevelH : canonicalLLevel βc hβord ∈ hull S)
    (hβδ : βc.1 ∈ δ)
    (hβlevel : ZFSet.pair βc.1 (canonicalLLevel βc hβord) ∈ f) :
    funcVal (collapseGraph M ⟨hull S, hull_mem S⟩).1
        (canonicalLLevel βc hβord) =
      canonicalLLevel (collapseValueCarrier M ⟨hull S, hull_mem S⟩ hβH)
        (SwarmM1.CondensationFiniteFragment.isOrdinal_collapse M
          ⟨hull S, hull_mem S⟩ βc.1 hβord hβH)
\end{lstlisting}

\begin{theorem}[Pointwise condensation]
Under the displayed elementary-hull and finite-hierarchy hypotheses,
\(c(L_\beta)=L_{c\beta}\).
\end{theorem}

\begin{proof}
Let \(V\) be the given transitive, pairing-closed and definable-closed region,
and let \(f\) be the finite hierarchy approximant containing
\((\beta,L_\beta)\). Reconstruct ordered pairs, functionality and the exact
domain in the elementary hull. Bounded-formula collapse and definable-over
preimages transfer every recursive hierarchy step to the collapsed structure.
Thus the image of \(f\) is again a hierarchy approximant. By uniqueness of
canonical levels, the collapsed entry \((\beta,L_\beta)\) must be
\((c\beta,L_{c\beta})\). Evaluating its second coordinate gives
\(c(L_\beta)=L_{c\beta}\).
\end{proof}

\begin{remark}[Formalization in Lean 4]
The approximant transfer and entry identification are
\begin{itemize}[leftmargin=1.5em,itemsep=0pt,parsep=0pt,topsep=2pt]
  \item \lean{isLHierarchyApprox_collapse};
  \item \lean{collapse_level_of_entry}.
\end{itemize}
The pointwise conclusion is \lean{collapse_canonicalLLevel}.
\end{remark}

The argument is pointwise and does not identify the whole collapse with a
canonical level. A separate explicit transitive region demonstrates why that
stronger assertion is false.

\subsection{Finite canonical GCH from \texorpdfstring{\(V=L\)}{V=L}}

Genuine \(V=L\) supplies every set in a small canonical level:
\lean{exists_smallCanonicalLevel_of_VEqualsL}. The equivalence
\lean{canonicalCondensation_iff_smallCanonicalLevel} converts that statement
into canonical condensation:

\begin{theorem}[Condensation and finite canonical GCH]
Let \(M\models V=L\). For every finite \(n\) and every
\(A\in\mathcal P^M(\aleph_n^L)\), one has \(A\in L_{\aleph_{n+1}^L}\).
Moreover, \(\mathcal P^M(\aleph_n^L)\) is internally bijective with
\(\aleph_{n+1}^L\) for every \(n\).
\end{theorem}

\begin{lstlisting}[style=lean]
theorem canonicalCondensation_of_VEqualsL
    {M : ZFCTransModel.{u}} (hML : VEqualsL M) :
    SwarmM1.RootGCH.CanonicalCondensation M
\end{lstlisting}

The corresponding finite-GCH export is:
\begin{lstlisting}[style=lean]
theorem finiteCanonicalGCH_of_VEqualsL
    {M : ZFCTransModel.{u}} (hML : VEqualsL M) :
    SwarmM8.RootSize.FiniteCanonicalGCH M
\end{lstlisting}

\begin{proof}
Fix a finite stage and a subset \(A\) of the displayed canonical aleph. By
\(V=L\), choose a canonical level containing \(A\), then take a sufficiently
large successor-closed region and a small elementary hull containing the level,
its approximant, \(A\), and the required parameters. Pointwise condensation
identifies the collapsed level with a canonical level below the appropriate
successor. The small-hull injection supplies the required bound. The forward
power-set injection, the reverse Hartogs injection, and internal
Cantor--Bernstein then yield finite canonical GCH.
\end{proof}

\begin{remark}[Formalization in Lean 4]
The central existence theorem is
\lean{exists_smallCanonicalLevel_of_VEqualsL}; the two final exports are
\lean{canonicalCondensation_of_VEqualsL} and
\lean{finiteCanonicalGCH_of_VEqualsL}.
\end{remark}

Root constructible GCH is therefore proved from genuine \(V=L\) through internal
condensation, without external cardinality transport.
\section{De Dicto GCH Switches and Normalized FSS2 Buttons}
\label{sec:switches-fss2}

\subsection{The fixed-index GCH obstruction}
\label{sec:switches-delta}

The fixed-\(L\) GCH predicates do not provide two independent one-step
switches. A common countable L\'evy collapse makes both predicates
CH-equivalent on a forcing cone. The formal theorem is a refutation, not a
missing wrapper.

\begin{proposition}[No two independent fixed-index GCH switches]
No one-step control family with two independent switches can have those
switches represented, at each current node, by the displayed existential GCH
predicates at two fixed infinite ground ordinals.
\end{proposition}

\begin{lstlisting}[style=lean]
theorem no_oneStep_two_fixed_GCH_switches
    {r : CTM.{u}} {ι : Type} [Fintype ι]
    (C : OneStepControlFamilyModal Frame r ι Bool)
    (κ : Bool → ZFSet.{u})
    (hκord : ∀ b, IsInternalOrdinal r.1 (κ b))
    (hinf : ∀ b, ZFSet.omega ⊆ κ b)
    (hswitch : ∀ (N : CTM.{u}) (hRN : CTMForcingExtends r N) (b : Bool),
      Satisfies Frame N (C.switch b) ↔
        ∃ κnext : ZFSet.{u},
          GCHAt N.1 (hRN.carrier_subset (hκord b).1) κnext) : False
\end{lstlisting}

\begin{proof}
Collapse both fixed infinite ground ordinals simultaneously to \(\omega\).
At every node above this common extension, each displayed existential GCH
predicate is equivalent to CH: countability of the base cardinal identifies
the power-set bijection with the continuum hypothesis. Transitivity places
every such node in the cone above the collapse. Now set the first switch to
false and the second to true while preserving the first as false, as required
by independent one-step controls. Since both switch predicates are equivalent
to CH on that cone, their truth values must coincide, a contradiction. This
refutes two independent fixed-index switches, not a single switch, the shifted
family, or the rooted modal theorem.
\end{proof}

\begin{remark}[Formalization in Lean 4]
The simultaneous collapse is
\leanlong{CollapseExistence.exists_ctm_forcingExtends_internalBij_omega_pair};
the CH equivalence is \lean{gchAt_exists_countable_iff_CH}, and the modal
obstruction is \lean{no_oneStep_controls_of_cone_CH_equivalent}.
\end{remark}

\subsection{Shifted de dicto GCH switches}

The stage \(m=0\), based at \(\aleph_\omega\), is not treated as regular. The
external arithmetic check is explicit:

\begin{lstlisting}[style=lean]
theorem not_isRegular_aleph_omega0 :
    ¬ (Cardinal.aleph Ordinal.omega0.{u}).IsRegular
\end{lstlisting}

The issue is the singular limit/reindexing arithmetic and the absence of a
regularity premise, not the nonexistence of an \lean{omegaAddSwitch 0}
sentence. The completed control construction avoids the unshifted singular
operation and uses the positive shifted family:

\begin{lstlisting}[style=lean]
noncomputable def shiftedSwitch (n : ℕ) : ForcingModalHL.SetSentence :=
  currentSwitchSentence (internalAlephOmegaAddFormula (n + 1))

theorem shiftedSwitch_eq_shift (n : ℕ) :
    shiftedSwitch n = OmegaAddControlAssembly.omegaAddSwitch (n + 1) := rfl
\end{lstlisting}

The semantics is exact: \lean{ctmRealize_shiftedSwitch} identifies realization
with \lean{shiftedGCH}, namely GCH at the current stage
\(\aleph_{\omega+n+1}\) and its successor. The current base and successor are
recomputed in every extension; they are not frozen in \(L\).

\subsection{Lower-preserving flips and local chain conditions}

The remaining arithmetic interface is local to a predecessor's current GCH:

\begin{lstlisting}[style=lean]
def LocalGCHAddChainCondition : Prop :=
  ∀ (w : CTM.{u}) (j : ℕ), omegaAddGCH w.1 j →
    SetAt (positiveAddPoset w.1 j)
      (internalAlephOmegaAdd w.1 (j + 1)).1
\end{lstlisting}

It does not assert a chain condition after a false predecessor and does not
make all switches true. The completed internal \(\Delta\)-system theorem
supplies this condition. The two operations are then packaged by

\begin{lstlisting}[style=lean]
theorem lowerPreservingShiftedFlips_local
    (HC : LocalGCHAddChainCondition.{u}) :
    LowerPreservingFlips (fun (M : ZFCTransModel.{u}) (n : ℕ) =>
      shiftedGCH M n) where
  setTrue := setTrue_shifted_lowerPreserving
  setFalse := setFalse_shifted_lowerPreserving_local HC
\end{lstlisting}

The true flip is direct; the false flip uses the local predecessor-GCH chain
condition. Their composition realizes every finite Boolean switch pattern
while preserving all lower switches and reflecting fixed-\(L\) buttons. No
unrestricted preservation claim is made for higher switches. There is no
declaration named \lean{GCHOnLowerPreservation} in the artifact; the
implemented intermediate interface is \lean{lowerPreservingShiftedFlips_local},
with \lean{SwarmM2.LocalGCHOff.LocalGCHAddChainCondition} as its premise.

For the release's FSS2 control assembly, the strengthened operations
\leanlong{exists_ctm_setTrue_shiftedSwitch_fss2_reflect} and
\leanlong{exists_ctm_setFalse_shiftedSwitch_fss2_reflect} reflect the FSS2
sentence buttons themselves, not merely the older fixed-\(L\) family. The
constructor \lean{rootedFSS2Flips} packages these operations, obtaining the
local chain condition from
\lean{canonicalInternalDeltaSystems_of_pivotalRecursion}.

\subsection{Why popular fibres are not a chain-condition shortcut}

The canonical popular-fibre interface is false at every CTM and finite stage:

\begin{proposition}[Popular-fibre obstruction]
At every CTM \(w\) and finite stage \(j\), let \(\kappa\) and \(a\) be the
current cardinal and product point set displayed below. Then the canonical
popular-fibre bound fails for \(\kappa\) and \(a\); no GCH premise is needed
for this counterexample.
\end{proposition}

\begin{lstlisting}[style=lean]
theorem not_popularFibreBound_canonical (w : CTM.{u}) (j : ℕ) :
    ¬ PopularFibreBound w.1
      (internalAlephOmegaAdd w.1 (j + 1)).1
      (ZFSet.prod (internalAlephOmegaAdd w.1 (j + 1)).1
        (internalAlephOmegaAdd w.1 (j + 1 + 1 + 1)).1)
      (CohenAdd.prod_mem w.1 (internalAlephOmegaAdd w.1 (j + 1)).2
        (internalAlephOmegaAdd w.1 (j + 1 + 1 + 1)).2)
\end{lstlisting}

\begin{proof}
Take the complete family of unordered pairs, diagonal pairs included. Every
member is small below the displayed \(\kappa\). For a fixed point \(p\), the
star map \(q\mapsto\{q,p\}\) injects the whole point set into the fibre at
\(p\). Since the point set contains an internal copy of \(\kappa^{+}\), every
fibre is large; thus every point is popular. The popular-point set therefore
contains the entire point set and cannot inject into \(\kappa\). A star over
one fixed point also makes the complete family itself large. This violates
the proposed popular-fibre bound before any GCH hypothesis is used.
\end{proof}

The counterexample refutes the shortcut, not the internal \(\Delta\)-system
property itself.

\subsection{Internal generalized \texorpdfstring{\(\Delta\)}{Delta}-systems by pivotal recursion}

The internal property requires the family, the output subfamily, the root and
all size data to belong to the model. Largeness is expressed by the absence of
an internal injection into \(\kappa\), not by an external cardinal estimate.

\begin{lstlisting}[style=lean]
def HasInternalDeltaSystem (M : ZFCTransModel.{u})
    (κ a : ZFSet.{u}) (ha : a ∈ M.carrier) : Prop :=
  ∀ U : ZFSet.{u}, U ∈ M.carrier → U ⊆ internalPowerset M a ha →
    (∀ D ∈ U, SmallBelow M κ D) → ¬ InternalInj M U κ →
    ∃ V R : ZFSet.{u}, V ∈ M.carrier ∧ R ∈ M.carrier ∧ V ⊆ U ∧
      ¬ InternalInj M V κ ∧ SmallBelow M κ R ∧
      (∀ D ∈ V, R ⊆ D) ∧ ∀ D ∈ V, ∀ E ∈ V, D ≠ E → D ∩ E = R
\end{lstlisting}

\begin{theorem}[Canonical internal generalized \(\Delta\)-systems]
At every CTM \(w\) and finite stage \(j\), predecessor current GCH at \(j\)
implies the canonical internal generalized \(\Delta\)-system interface at
\(j+1\), including its displayed internal largeness and common small-root
requirements.
\end{theorem}

\begin{lstlisting}[style=lean]
theorem canonicalInternalDeltaSystems_of_pivotalRecursion :
    CanonicalInternalDeltaSystems.{u} :=
  canonicalInternalDeltaSystems_of_boundedIntersection
    canonicalBoundedIntersectionSubfamilies_of_pivotalRecursion
\end{lstlisting}

\begin{proof}[Proof mechanism]
Construct synchronized internal families and their order codes. At a putative
first default, every earlier recursive value belongs to the synchronized
family. Internal predecessor bounds collect their global codes, and the least
unbounded coordinate supplies a fresh candidate above those bounds. This
contradicts the condition that no pivotal good candidate exists at that
default stage, so no default occurs. Minimality is used only to know that all
earlier values lie in the synchronized family.

Freshness makes the recursive graph injective and internally
\(\theta\)-bijective with its range, proving largeness. For two selected sets,
the previous-below condition and the synchronized order-code argument force
every common point to a coordinate below the pivot. All pairwise intersections
then lie in the internal set of coded values below the chosen bound, which
injects into \(\kappa\). Predecessor GCH and trace coding make all traces equal
to one root \(R\), yielding the required pairwise intersections \(D\cap E=R\).
The final subfamily is intersected with the original family; removal of the
possible empty default preserves largeness.

\end{proof}

No popular-fibre bound, external well-foundedness of the selected order, or
ambient cardinality transport is used. The canonical statement retains its
predecessor-GCH hypothesis at each node and stage; it does not assert a
\(\Delta\)-system for every arbitrary family unconditionally.

\begin{remark}[Formalization in Lean 4]
The previous-below condition is \lean{PreviousBelow}, and the bounded trace
reduction is \lean{canonicalInternalDeltaSystems_of_boundedIntersection}. The
completed constructor is
\lean{canonicalInternalDeltaSystems_of_pivotalRecursion}.
\end{remark}
\subsection{Original \texorpdfstring{\(\omega_n^L\)}{omega(n,L)} buttons: scope and formal status}
\label{sec:fss2}

The original button \(b_n\) asserts that \(\omega_n^L\) is not a cardinal.
Hamkins--Leibman--L\"owe explain that finite patterns can be pushed over \(L\),
but genuine independence requires control in every forcing extension of \(L\).
Their collapse example involving \(\aleph_2^L\) leaves that independence
unresolved: ``we do not actually know whether the original buttons ... are
independent over \(L\) or not'' \cite[\S4, aside]{HamkinsLeibmanLowe2012}.
The same aside lists alternative independent families.

The FSS2 alternative of Friedman--Fuchino--Sakai is
\[
  \varphi_n\quad:=\quad
  \text{there is an injection from }\aleph_{n+2}^L
  \text{ into }\mathcal P(\aleph_n^L).
\]
Proposition 5.1 proves the required independence in the source's stated
setting, namely GCH below \(\aleph_\omega\) and finite
\(\aleph_n=\aleph_n^L\), with \(V=L\) as the principal example
\cite{FriedmanFuchinoSakai2016}. Its proof uses a full-support product and an
above/below factorization. Proposition 5.1 is in arXiv:1607.01625, not in
arXiv:1207.5841. The Lean development proves a finite-local analogue required
by rooted controls, not that arbitrary infinite proposition or its full-product
preservation theorem.

\subsection{FSS2 semantics and first-order syntax}

The semantic button is an internal injection graph:
\begin{lstlisting}[style=lean]
def FSS2Button (w : CTM.{u}) (n : ℕ) : Prop :=
  InternalInj w.1 (canonicalLAleph w.1 (n + 2)).1
    (internalPowerset w.1 (canonicalLAleph w.1 n).1
      (canonicalLAleph w.1 n).2)
\end{lstlisting}

The old-language sentence is obtained from a closed new-language formula:
\begin{lstlisting}[style=lean]
noncomputable def fss2Free (n : ℕ) : FreeFormula 0 0 :=
  freeExistsLast (freeExistsLast (fss2AtFormula.{u} n))

noncomputable def fss2Sentence (n : ℕ) : ForcingModalHL.SetSentence :=
  ZFCForcingIteration.SyntaxBridge.toOldSentence
    (closeFree (fss2Free.{u} n))
\end{lstlisting}

The realization theorem \lean{ctmRealize_fss2Sentence} proves exact
equivalence with \lean{FSS2Button}. Persistence
\lean{ctmRealize_fss2Sentence_persistent} follows by lifting the old injection
and the old power set to every forcing extension. Initial falsity follows from
finite canonical GCH under genuine \(V=L\). The alternative is therefore not a
repackaging of the original noncardinality buttons. Indeed,
\lean{exists_fss2_zero_with_all_original_buttons_unpressed} constructs a node
where FSS2 button zero is true and every original fixed-\(L\) button sentence
is false.

Current-cardinal representatives \(\kappa_n=|\aleph_n^L|\), rather than the
displayed constructible ordinals themselves, drive the bounded-Add factors.

\subsection{Normalized names: \leanmodule{smallSectionNames} and \leanmodule{smallNameCode}}

A normalized nice name retains positive conditions in selected maximal
antichain fibres:
\begin{lstlisting}[style=lean]
noncomputable def normalizedNiceName {M : ZFCTransModel.{u}}
    (ℙ : ForcingPoset M) {k : ℕ}
    (φ : setLanguage.BoundedFormula (Fin k) 1)
    (π : Fin k → ZFSet.{u}) (S D : ZFSet.{u}) : ZFSet.{u} :=
  ZFSet.pairSep (fun σ p => ∃ A : ZFSet.{u}, ZFSet.pair σ A ∈ S ∧
    p ∈ A ∧ ZFSet.pair σ p ∈ forcingPairs ℙ φ π D) D ℙ.P
\end{lstlisting}

The theorem \lean{valG_normalizedNiceName} proves that its generic evaluation
is exactly the original one, using maximality, genericity, decision density
and compatibility in the generic filter. Each normalization uses its own
parameter vector \lean{![η]}, not a shared parameter or a check name.

The small-section universe contains precisely candidate names whose condition
fibres lie in a prescribed internal universe:
\begin{lstlisting}[style=lean]
noncomputable def smallSectionNames {M : ZFCTransModel.{u}}
    (ℙ : ForcingPoset M) {τ S : ZFSet.{u}} (hτ : τ ∈ M.carrier)
    (hτN : IsPName ℙ τ) : ZFSet.{u} :=
  ZFSet.sep (fun N => ∀ σ ∈ pNameDomain τ hτ hτN,
    countableSection N ℙ.P σ ∈ S) (candidateSubsets hτ hτN)
\end{lstlisting}

Since normalized fibres are antichains, \(\operatorname{SetAt}(\mathbb P,\kappa)\) places them in
\lean{smallSubsetUniverse}. The flattened code then records each
section through a subset of \(\kappa\):
\begin{lstlisting}[style=lean]
def CodedSection (P Q S e N σ α : ZFSet.{u}) : Prop :=
  ∃ A B : ZFSet.{u}, A ∈ S ∧ B ∈ Q ∧ ZFSet.pair A B ∈ e ∧
    (∀ p, p ∈ A ↔ p ∈ P ∧ ZFSet.pair σ p ∈ N) ∧ α ∈ B

noncomputable def smallNameCode (D P κ Q S e N : ZFSet.{u}) : ZFSet.{u} :=
  ZFSet.pairSep (CodedSection P Q S e N) D κ
\end{lstlisting}

\begin{proposition}[Flattened-code injectivity]
Let \(e:S\hookrightarrow\mathcal P^M(\kappa)\) be an internal injection. Then
the map sending each small-section name \(N\) to its flattened code in
\(\mathcal P^M(D\times\kappa)\) is itself an internal injection.
\end{proposition}

\begin{proof}
Let two names have the same flattened code and fix \(\sigma\in D\). Their
sections \(A_1,A_2\) are mapped by the internal injection \(e\) to subsets
\(B_1,B_2\subseteq\kappa\). For \(a\in B_1\), the common code supplies a
section \(A_2'\) and a coded value \(B_2'\) for the second name. The global
section equation gives \(A_2'=A_2\), and functionality of \(e\) gives
\(B_2'=B_2\). Symmetry yields \(B_1=B_2\), and injectivity of \(e\) gives
\(A_1=A_2\). Empty coded subsets are included by extensionality. Since both
names are subsets of \(D\times\mathbb P\), equality of every section implies
literal equality of the names. The graph is an internal injection
\(\mathrm{Names}\hookrightarrow\mathcal P^M(D\times\kappa)\), not merely an
external one.
\end{proof}

Composition with domain, square and GCH injections gives
\[
  \mathrm{Names}\hookrightarrow\mathcal P(D\times\kappa)
  \hookrightarrow\mathcal P(\kappa\times\kappa)
  \hookrightarrow\mathcal P(\kappa)\simeq\theta.
\]
The current-cardinal constructor has exact inputs:
\begin{lstlisting}[style=lean]
noncomputable def currentSmallSectionPowerSetNameBound
    {w : CTM.{u}} {ℙ : ForcingPoset w.1} {G : Set ZFSet.{u}}
    (E : PNameGenericExtension ℙ G) (n : ℕ)
    (D : FSS2InactiveData w n)
    (hPcode : InternalInj w.1 ℙ.P
      (internalPowerset w.1 (currentLAlephCardinal w.1 n).1
        (currentLAlephCardinal w.1 n).2))
    (hcc : SetAt ℙ (currentLAlephCardinal w.1 n).1) :
    PowerSetNameBound w.1 E.toZFCTransModel
      (currentLAlephCardinal w.1 n).1
      (currentLAlephCardinal w.1 (n + 1)).1
      (E.ext_toModel (currentLAlephCardinal w.1 n).2)
\end{lstlisting}

The check-name domain bijection supplies \(D\hookrightarrow\kappa_n\);
infinitude and square coding are at \(\kappa_n\); inactivity supplies
\(\mathcal P(\kappa_n)\simeq\kappa_{n+1}\); and the initial ordinal supplies
the parameter needed for uniform antichain selection. Raw
\lean{candidateSubsets} is only the ambient validity set, not the claimed
sharp bound.

\subsection{\leanmodule{levyPadGraph} inclusions and compatibility reflection}

The literal inclusion \(P_k\to P_{k+1}\) enlarges support and coordinate
domains while preserving the same strict support witness:
\begin{lstlisting}[style=lean]
noncomputable def fss2FactorInclusionMap (M : ZFCTransModel.{u}) (k : ℕ) :
    CompatibilityReflectingMap (fss2AddPoset M k)
      (fss2AddPoset M (k + 1))
\end{lstlisting}

\begin{lemma}[Compatibility reflection]
If \(p,q\in P_k\) have a common extension in \(P_{k+1}\), then they have a
common extension in \(P_k\). The inclusion therefore maps set antichains to
set antichains and yields
\(\operatorname{SetAt}(P_{k+1},\theta)\Rightarrow\operatorname{SetAt}(P_k,\theta)\).
\end{lemma}

\begin{proof}
Let \(U=p\cup q\). A common extension \(t\in P_{k+1}\) contains both graphs,
so functionality of \(t\) implies that \(p\) and \(q\) agree on their common
domain. At support \(\omega\), \(U\) is finite and hence is itself a condition.
At successor support \(\kappa=\delta^+\), both graphs inject into \(\delta\);
tagged-union arithmetic and a square code give \(U\hookrightarrow\delta\).

Let \(D=\operatorname{dom}(U)\), choose a fixed column
\(C=\delta\times\{\alpha\}\) in the coordinate space, and set \(E=D\cup C\).
Pad \(U\) by false values on \(E\setminus D\), forming
\(V=U\cup((E\setminus D)\times\{\varnothing\})\). This graph is total on \(E\)
and remains functional. First projection gives a bijection with \(E\), while
\(\delta\hookrightarrow C\subseteq E\). Thus \(V\) and \(\delta\) inject into
each other, and internal Cantor--Bernstein yields the exact strict support
bound. Since \(p,q\subseteq V\), \(V\) is a common extension in \(P_k\).
Distinct range conditions have distinct preimages, and the range is an
antichain by the reflection just proved. The chain condition therefore descends
with the required quantifier order.
\end{proof}

\begin{remark}[Formalization in Lean 4]
The overlap condition is \lean{GraphAgree p q}, the finite-support union lemma
is \lean{union_common_extension}, and the padding is
\lean{levyPadGraph}:
\begin{lstlisting}[style=lean]
noncomputable def levyPadGraph (p δ ε : ZFSet.{u}) : ZFSet.{u} :=
  p ∪ ZFSet.prod (ε \ δ) ({∅} : ZFSet.{u})
\end{lstlisting}
Compatibility reflection transports \lean{SetAt} backwards.
\end{remark}

For \(m<n\), inactivity at \(m\) supplies the sharp chain condition at the
successor factor; pulling it back and weakening the bound gives
\(\operatorname{SetAt}(P_m,\kappa_n)\). Inactivity at \(n\) separately gives
GCH at \(\kappa_n\) and \(P_m.P\hookrightarrow\mathcal P(\kappa_n)\), including
the boundary \(n=m+1\). No GCH premise at \(m+1\) is used.

\subsection{One-factor FSS2 preservation}

\begin{theorem}[Single-factor step]
Assume the uniform single-factor low-name-bound hypothesis. Let \(w\) be a CTM
at which FSS2 button \(m\) is false. For every generic extension \(v\) of \(w\)
by the recomputed bounded-Add factor \(P_m\), button \(m\) is true at \(v\),
and for every \(n\neq m\), if button \(n\) was false at \(w\), then it remains
false at \(v\).
\end{theorem}

\begin{lstlisting}[style=lean]
theorem fss2AddPoset_step (H : SingleFactorLowNameBound.{u})
    (w : CTM.{u}) (m : ℕ) {G : Set ZFSet.{u}}
    (E : PNameGenericExtension (fss2AddPoset w.1 m) G)
    (hm : ¬ FSS2Button w m) :
    let v : CTM := ⟨E.toZFCTransModel,
      CHSwitchAudit.mgCarrier_countable w.2 (fss2AddPoset w.1 m) G⟩
    FSS2Button v m ∧
      ∀ n : ℕ, n ≠ m → ¬ FSS2Button w n → ¬ FSS2Button v n
\end{lstlisting}

\begin{proof}
The generic bounded-Add injection presses coordinate \(m\). For \(n<m\), split
at the successor boundary. If \(m=n+1\), the boundary chain condition and
ground cover give inactivity at \(n\). If \(n+2\le m\), no new short functions
below \(\kappa_m\) preserve both successor structures and the base power set,
again giving inactivity at \(n\). For \(m<n\), inactivity at \(m\) supplies
the chain-condition certificate, inactivity at \(n\) supplies current GCH and
the condition-set code, and the normalized small-section name bound rules out
a new FSS2 injection. Finally, every old true FSS2 button persists because its
old internal injection remains available in the extension.
\end{proof}

\begin{remark}[Formalization in Lean 4]
The active-coordinate theorem is
\lean{fss2Button_of_fss2AddPoset_generic}; the two lower cases use
\lean{inactiveData_fss2AddPoset_at_succ_of_delta} and
\lean{inactiveData_fss2AddPoset_of_large_index}. The higher case consumes
\lean{SingleFactorLowNameBound}, and persistence is
\lean{fss2Button_persistent}.
\end{remark}

\subsection{Ascending realization of finite FSS2 patterns}

The following exact induction invariant is the heart of the finite-local
construction:

\begin{theorem}[Ascending realization]
Write \(B_k(w)\) for the FSS2 button at coordinate \(k\) in \(w\). Assume the
uniform single-factor low-name-bound hypothesis and let
\(\varepsilon:\mathbb N\to\mathrm{Bool}\) satisfy
\(\varepsilon_k=\mathsf{false}\Rightarrow\neg B_k(w)\) for every \(k\). For
every \(N\), there is a forcing extension \(v\) of \(w\) such that
\begin{enumerate}[label=(\roman*),leftmargin=2em,itemsep=0pt]
  \item \(B_k(v)\) holds for every \(k<N\) with
  \(\varepsilon_k=\mathsf{true}\);
  \item \(B_k(v)\) fails for every \(k\) with
  \(\varepsilon_k=\mathsf{false}\), including indices beyond \(N\).
\end{enumerate}
\end{theorem}

\begin{lstlisting}[style=lean]
theorem exists_fss2PatternSequence (H : SingleFactorLowNameBound.{u})
    (w : CTM.{u}) (ε : ℕ → Bool)
    (hfalse₀ : ∀ k : ℕ, ε k = false → ¬ FSS2Button w k) : ∀ N : ℕ,
      ∃ v : CTM.{u}, CTMForcingExtends w v ∧
        (∀ k : ℕ, k < N → ε k = true → FSS2Button v k) ∧
        (∀ k : ℕ, ε k = false → ¬ FSS2Button v k)
\end{lstlisting}

\begin{proof}[Induction on \(N\)]
At \(N=0\), the true requirement is vacuous and the initial falsity hypothesis
is the false invariant. At a successor with \(\varepsilon N=\texttt{false}\),
no forcing is needed. If \(\varepsilon N=\texttt{true}\) and the button is
already true, the previous witness is reused. Otherwise choose a generic for
the recomputed \(N\)-factor and compose the old forcing extension with this
new one by general two-step iteration. Truths below \(N\) persist, the new
factor presses \(N\), and the one-factor preservation theorem keeps every
requested-false coordinate false. This includes lower, higher, current and not-yet-visited
future coordinates. The induction therefore never loses a future false button
before its turn.
\end{proof}

Figure~\ref{fig:fss2-iteration} separates the two preservation regimes used at
every nontrivial step of this induction.

\begin{figure}[htbp]
\centering
\resizebox{0.98\textwidth}{!}{%
\begin{tikzpicture}[
  stage/.style={draw, rounded corners, minimum width=1.15cm,
    minimum height=0.75cm, align=center, font=\small, inner sep=4pt},
  dots/.style={align=center, inner sep=0pt, outer sep=0pt},
  arrow/.style={-{Latex[length=2.2mm]}, thick},
  factorlabel/.style={above=2pt, font=\scriptsize},
  note/.style={draw, rounded corners, align=left, text width=5.4cm,
    font=\small, inner sep=0.20cm}
]
  \node[stage] (w0) at (0,0) {\(w_0\)};
  \node[stage] (w1) at (3.0,0) {\(w_1\)};
  \node[dots] (dots) at (4.55,0) {\(\cdots\)};
  \node[stage] (wi) at (6.1,0) {\(w_i\)};
  \node[stage] (wj) at (8.7,0) {\(w_{i+1}\)};
  \node[dots] (dots2) at (10.15,0) {\(\cdots\)};
  \node[stage] (wN) at (12.75,0) {\(w_N\)};

  \draw[arrow] (w0.east) -- node[factorlabel]{factor \(0\)} (w1.west);
  \draw[arrow] (w1.east) -- (dots.west);
  \draw[arrow] (dots.east) -- (wi.west);
  \draw[arrow] (wi.east) -- node[factorlabel]{factor \(i\)} (wj.west);
  \draw[arrow] (wj.east) -- (dots2.west);
  \draw[arrow] (dots2.east) -- node[factorlabel]{factor \(N-1\)} (wN.west);

  \node[note] (high) at (2.6,-2.25) {\textbf{Lower coordinate \(j<i\): high-factor closure}\par
    \(i=j+1\): successor-boundary inactivity\par
    \(j+2\le i\): large-index no-new-short-functions\par
    preserves power sets and both successors};
  \node[note] (low) at (10.15,-2.25) {\textbf{Higher coordinate \(i<j\): normalized names}\par
    \(\operatorname{SetAt}(P_i,\kappa_j)\) from inactivity at \(i\)\par
    \(P_i.P\hookrightarrow\mathcal P(\kappa_j)\) from inactivity at \(j\)\par
    current GCH and small-section name bounds};
  \draw[->,gray!65!black] (high.north east) to[out=90,in=-115,looseness=0.10] (wj.250);
  \draw[->,gray!65!black] (low.north west) to[out=90,in=-65,looseness=0.10] (wj.290);

  \node[draw,rounded corners,align=center,text width=12.85cm,font=\small,
    inner sep=0.25cm] (inv) at (6.375,-4.80)
    {\textbf{Invariant at every stage:} all requested-false coordinates remain
    false, including future indices; old true buttons persist by
    \lean{fss2Button_persistent}.};
\end{tikzpicture}}
\caption{Here \(w_i\) denotes the witness at induction stage \(N=i\); a
nontrivial edge \(w_i\to w_{i+1}\) presses factor \(i\), while skipped steps
are identities. Lower coordinates use high-factor closure; higher coordinates
use normalized names, \(\operatorname{SetAt}\), current GCH and small-section
bounds. Factors and current cardinals are recomputed at each node, and both
preservation regimes are discharged anew at every nontrivial step.}
\label{fig:fss2-iteration}
\end{figure}

The finite wrapper \lean{fss2ButtonPatternOfSingleFactorLowNameBound} extends
\(\varepsilon\) by \texttt{true} outside its finite index set, so the global
false invariant imposes no requirement outside the requested finite domain.
Its interface assumes that every button already true at the current node is
assigned \texttt{true}. The precise claim is therefore realization of every
finite pattern \textbf{extending the currently pressed buttons}, not a pattern that
contradicts a persistent truth. Empty and singleton patterns follow from the
same induction; no infinite simultaneous product is constructed.

\subsection{The concrete constructor in \leanmodule{Phase19.RootedAssembly}}

The conditional wrapper
\lean{hamkins_lowe_unconditional_rooted_of_smallSectionNameBound} still takes
a \lean{SmallSectionNameBoundConstructor}. In namespace
\texttt{Phase19.RootedAssembly}, the final module supplies
\lean{concreteSmallSectionNameBoundConstructor}. This is exactly
\lean{currentSmallSectionPowerSetNameBound} instantiated with its proved
coding and chain-condition inputs. The ascending finite pattern then instantiates
\lean{hamkins_lowe_unconditional_of_fss2ButtonPattern}, whose control assembly
combines persistence, initial falsity and shifted switches. The conclusion is
the exact rooted theorem of Section~\ref{sec:introduction}.

No universal complement-preservation premise for the full-support product is
used. The source proposition supplies the button family and the mathematical
blueprint; the formal proof discharges a different, finite-local induction
whose every step is checked in the kernel.
\section{Formalization Architecture, Audit, and Conclusion}
\label{sec:formalization}

\subsection{Seventeen-module dependency architecture}
\label{sec:architecture}

The canonical development contains seventeen complete source files in
\leanfile{Standalone/HL/}, not re-export wrappers. The five layers separate
concerns while retaining a single acyclic import graph. The final theorem's
import closure contains fourteen of them: the six-formula counterexample,
legacy integration audit and independent ergodic module are verified release
components, but are not ancestors of \leanfile{HamkinsLoweFinal.lean}.

\begin{enumerate}[leftmargin=2em,label=\Roman*.]
  \item \textbf{Pure modal logic.} \leanfile{HamkinsLoweModal.lean} supplies
  syntax, semantics, the Hilbert calculus and finite completeness. The
  finite-canonical counterexample, independent controls, integration audit and
  baled-pre-tree unraveling refine that core.
  \item \textbf{Forcing syntax and symbolic dynamics.}
  \leanfile{ForcingModalHL.lean} introduces first-order forcing syntax and
  conditional translations; \leanfile{ForcingErgodicHL.lean} independently
  develops symbolic trajectories, Bernoulli measures and almost-sure
  frequencies.
  \item \textbf{Relativized ZFC and forcing.}
  \leanfile{ZFCForcingHL.lean} defines transitive models, posets, names and
  genericity; \leanfile{ZFCForcingTheorem.lean} proves uniform forcing truth
  and internal recursion; \leanfile{ZFCCohenLevy.lean} supplies concrete
  Cohen/L\'evy constructions and Woodin non-amalgamation.
  \item \textbf{Iteration and constructibility.}
  \leanfile{HamkinsLoweComplete.lean} introduces CTM frames and semantic
  boundaries. Products and general iteration are handled by
  \leanfile{ZFCForcingIteration.lean} and \leanfile{HamkinsLoweMain.lean}.
  \leanfile{HamkinsLoweUnconditional.lean} constructs the concrete box and
  \(.2\). Internal constructibility comes from
  \leanfile{ZFCConstructibility.lean}; satisfaction and square arithmetic are
  completed in \leanfile{ZFCSatisfactionAndSquares.lean}.
  \item \textbf{Final assembly.} \leanfile{HamkinsLoweFinal.lean} integrates
  pointwise condensation, shifted switches, internal \(\Delta\)-systems, FSS2
  syntax and normalized names, and closes the rooted theorem.
\end{enumerate}

Figure~\ref{fig:module-dag} displays the principal import dependencies; the
census below records every module and its mathematical role.

\subsection{Exact census of the \leanmodule{Standalone/HL} modules}

The census below is computed from the sealed sources. The total is
\textbf{114,632 lines}. The full declaration inventory, including [P]/[C]/def
status and all SHA-256 hashes, is in \leanfile{results/HL_Integration/MODULES.md}.

{\scriptsize
\centering
\renewcommand{\arraystretch}{1.08}
\setlength{\tabcolsep}{2pt}
\begin{tabularx}{0.95\linewidth}{@{}r>{\raggedright\arraybackslash}p{0.38\linewidth}rY@{}}
\toprule
\# & Module & Lines & Principal content \\
\midrule
1 & \leanfile{HamkinsLoweModal.lean} & 1389 & S4.2 syntax, finite completeness and nondegenerate ratchets \\
2 & \leanfile{HamkinsLoweFiniteCanonicalCounterexample.lean} & 286 & Six-formula canonical obstruction \\
3 & \leanfile{HamkinsLoweIndependentControls.lean} & 909 & Independent controls, Jankov–Fine and finite joins \\
4 & \leanfile{HamkinsLoweIntegrationAudit.lean} & 314 & Kernel regression tests for legacy interfaces \\
5 & \leanfile{ForcingModalHL.lean} & 507 & First-order forcing syntax and conditional modal laws \\
6 & \leanfile{ForcingErgodicHL.lean} & 818 & Bernoulli trajectories, ergodicity and i.i.d. frequencies \\
7 & \leanfile{ZFCForcingHL.lean} & 3656 & Relativized ZFC models, posets, names and genericity \\
8 & \leanfile{ZFCForcingTheorem.lean} & 14652 & Uniform forcing theorem and internal recursion/replacement \\
9 & \leanfile{ZFCCohenLevy.lean} & 20460 & Cohen–Lévy infrastructure and Woodin non-amalgamation \\
\bottomrule
\end{tabularx}}

\medskip

\noindent\textit{Exact module census (continued).}

{\scriptsize
\centering
\renewcommand{\arraystretch}{1.08}
\setlength{\tabcolsep}{2pt}
\begin{tabularx}{0.95\linewidth}{@{}r>{\raggedright\arraybackslash}p{0.38\linewidth}rY@{}}
\toprule
\# & Module & Lines & Principal content \\
\midrule
10 & \leanfile{HamkinsLoweComplete.lean} & 751 & CTM frames, translation and semantic boundaries \\
11 & \leanfile{ZFCForcingIteration.lean} & 1323 & Ground–ground products and two-step equality \\
12 & \leanfile{HamkinsLoweMain.lean} & 2199 & General two-step iteration and rooted interfaces \\
13 & \leanfile{HamkinsLoweUnconditional.lean} & 2662 & Concrete box syntax, .2 and control infrastructure \\
14 & \leanfile{ZFCConstructibility.lean} & 2904 & Constructibility, canonical levels and L-cardinals \\
15 & \leanfile{ZFCSatisfactionAndSquares.lean} & 8678 & Internal Tarski/Gödel arithmetic and closed V=L \\
16 & \leanfile{S42Unraveling.lean} & 1185 & Baled-pre-tree unraveling and pre-lattice covers \\
17 & \leanfile{HamkinsLoweFinal.lean} & 51939 & Condensation, switches, \(\Delta\)-systems, FSS2 and final theorem \\
\bottomrule
\end{tabularx}}

\subsection{Declaration status and standard-axiom discipline}

The status labels describe the shape of a declaration, not the presence of a
proof hole. \Pstatus{} marks a concrete closed result, including a negative
theorem. \Cstatus{} marks a compiled reduction whose conclusion still takes a
project-specific semantic interface as an input, such as a box syntax, a
control family or a name bound. \textbf{def} marks a definition, structure or
constructor; a noncomputable definition can be a substantial completed
construction. Conditional wrappers may later be closed by a concrete
constructor, as happens for the final theorem. All of them elaborate without
\texttt{sorry} and use only the standard axioms.

\begin{figure}[!htbp]
\centering
\resizebox{0.98\textwidth}{!}{%
\begin{tikzpicture}[
  module/.style={draw, rounded corners, align=center, text width=2.05cm,
    minimum height=0.68cm, inner sep=1pt, font=\scriptsize, fill=white},
  release/.style={dashed,fill=gray!5},
  layer/.style={draw=gray!45, rounded corners, inner sep=0.20cm},
  dep/.style={-{Latex[length=2mm]}, semithick, gray!75!black},
  lab/.style={font=\small\bfseries, anchor=east}
]
  \begin{scope}[local bounding box=L1]
    \node[module] (modal) at (-4.8,0) {HamkinsLowe\\Modal};
    \node[module] (controls) at (-2.4,0) {Independent\\Controls};
    \node[module] (unravel) at (0,0) {S42\\Unraveling};
    \node[module,release] (six) at (-4.8,1.35) {FiniteCanonical\\Counterexample};
    \node[module,release] (audit) at (-2.4,1.35) {Integration\\Audit};
  \end{scope}
  \begin{scope}[on background layer]
    \node[layer,fit=(L1),inner sep=0.25cm] (F1) {};
  \end{scope}
  \node[lab] at ([xshift=-3mm]F1.west) {I. Pure modal};

  \begin{scope}[local bounding box=L2]
    \node[module] (fmodal) at (-2.4,-2.0) {Forcing\\ModalHL};
    \node[module,release] (ergodic) at (2.4,-2.0) {Forcing\\ErgodicHL};
  \end{scope}
  \begin{scope}[on background layer]
    \node[layer,fit=(L2),inner sep=0.25cm] (F2) {};
  \end{scope}
  \node[lab] at ([xshift=-3mm]F2.west) {II. Syntax/dynamics};

  \begin{scope}[local bounding box=L3]
    \node[module] (zfc) at (-2.8,-4.0) {ZFCForcing\\HL};
    \node[module] (theorem) at (0,-4.0) {ZFCForcing\\Theorem};
    \node[module] (cohen) at (2.8,-4.0) {ZFC Cohen\\Levy};
  \end{scope}
  \begin{scope}[on background layer]
    \node[layer,fit=(L3),inner sep=0.25cm] (F3) {};
  \end{scope}
  \node[lab,anchor=south east] at ([yshift=1mm]F3.north east)
    {III. ZFC/forcing};

  \begin{scope}[local bounding box=L4]
    \node[module] (complete) at (-6.0,-6.0) {HamkinsLowe\\Complete};
    \node[module] (iter) at (-3.6,-6.0) {Forcing\\Iteration};
    \node[module] (main) at (-1.2,-6.0) {HamkinsLowe\\Main};
    \node[module] (uncond) at (1.2,-6.0) {HamkinsLowe\\Unconditional};
    \node[module] (construct) at (3.6,-6.0) {ZFC\\Constructibility};
    \node[module] (satisfy) at (6.0,-6.0) {Satisfaction\\AndSquares};
  \end{scope}
  \begin{scope}[on background layer]
    \node[layer,fit=(L4),inner sep=0.25cm] (F4) {};
  \end{scope}
  \node[lab] at ([xshift=-3mm]F4.west) {IV. Iteration/\(L\)};

  \begin{scope}[local bounding box=L5]
    \node[module,text width=2.6cm] (final) at (0,-8.1) {HamkinsLoweFinal};
  \end{scope}
  \begin{scope}[on background layer]
    \node[layer,fit=(L5),inner sep=0.25cm] (F5) {};
  \end{scope}
  \node[lab] at ([xshift=-3mm]F5.west) {V. Assembly};

  \draw[dep] (modal.north) -- (six.south);
  \draw[dep] (modal.70) -- (audit.south west);
  \draw[dep] (modal.east) -- (controls.west);
  \draw[dep] (modal) -- (fmodal);
  \draw[dep] (controls.east) -- (unravel.west);
  \draw[dep] (fmodal.south) -- (complete.120);
  \draw[dep] (zfc.east) -- (theorem.west);
  \draw[dep] (theorem.east) -- (cohen.west);
  \draw[dep] (cohen.south) -- (complete.north);
  \draw[dep,rounded corners=2mm]
    (unravel.east) -| (5.8,-4.75) -- (complete.60);
  \draw[dep] (complete.east) -- (iter.west);
  \draw[dep] (iter.east) -- (main.west);
  \draw[dep] (main.east) -- (uncond.west);
  \draw[dep] (uncond.east) -- (construct.west);
  \draw[dep] (construct.east) -- (satisfy.west);
  \draw[dep] (satisfy.south) -- (final.north);
\end{tikzpicture}}
\caption{Principal import dependencies by layer. An arrow \(A\to B\) means
that module \(B\) imports module \(A\). Dashed nodes are verified release
components outside the import closure of \leanfile{HamkinsLoweFinal.lean}.
Every named module is a complete source in \leanfile{Standalone/HL/}.}
\label{fig:module-dag}
\end{figure}

\clearpage
\subsection{Verification matrix for the rooted theorem}
\label{sec:verification}

The matrix distinguishes concrete results, conditional interfaces, excluded
claims and separate future work. A [C] entry is not a proof hole; it is a
compiled reduction with a visible semantic premise.

{\scriptsize
\centering
\setlength{\tabcolsep}{2pt}
\begin{tabularx}{0.97\linewidth}{@{}>{\raggedright\arraybackslash}p{0.25\linewidth}>{\raggedright\arraybackslash}p{0.12\linewidth}Y@{}}
\toprule
Claim & Status & Exact Lean scope \\
\midrule
Rooted Hamkins--L\"owe equivalence & \Pstatus &
  \lean{Phase19.RootedAssembly.hamkins_lowe_unconditional_rooted}; only the
  stated \(V=L\) root realization is required. \\
Finite abstract S4.2 completeness & \Pstatus &
  \lean{s42_finite_completeness}; finite Kripke models, not by itself the
  forcing theorem. \\
Raw finite-closure nontransitivity & \Pstatus, negative &
  \lean{six_formula_counterexample} and
  \lean{rawSixClosureFrame_not_transitive}; relative MCSs only. \\
Absence of finite joins & \Pstatus, negative &
  \lean{sixFrame_no_finiteJoinPreOrder}; distinct from the six-formula
  example. \\
Finite rooted pre-lattice cover & \Pstatus &
  \lean{finitePreLatticeCover} and
  \lean{finitePreLatticeUnravelingReduction}; surjective bounded morphism. \\
Relativized ZFC forcing semantics & \Pstatus &
  \lean{ZFCForcingIntegration.forcingTheoremHolds} and packaged
  \lean{PNameGenericExtension}; no generic-existence premise hidden in
  \lean{ForcingTheoremHolds}. \\
Bernoulli shift and i.i.d. frequencies & \Pstatus &
  \lean{ergodic_shift_bernoulliMeasure},
  \lean{ae_limit_frequency_exists_iid}, and
  \lean{pure_switch_weight_dependence_bool}; symbolic trajectories. \\
Woodin non-amalgamation & \Pstatus, negative &
  \lean{Woodin.OrderType.exists_nonAmalgamatingPair} and
  \lean{forcingFrame_notS42}; literal generic directedness fails. \\
Concrete first-order \(.2\) & \Pstatus &
  \lean{ctmForcingTwoLaw_of_boxSyntax} applied to
  \lean{BoxSyntax.ctmForcingBoxSyntax}; the generic wrapper is [C]. \\
General two-step iteration & \Pstatus &
  \lean{ZFCForcingIteration.General.two_step_iteration_trans} in
  \leanfile{HamkinsLoweMain.lean}; ground-lift composition is a separate case. \\
Uniform coded satisfaction & \Pstatus &
  \lean{SatisfactionExtraction.uniformSatisfactionFormula}, with exact closed
  \lean{V_eq_L_sentence}; no incompleteness claim. \\
Hessenberg square codes & \Pstatus &
  \lean{internalInj_square_currentLAlephCardinal}; internal graph injections
  at every finite current stage. \\
Pointwise condensation & \Pstatus &
  \lean{collapse_canonicalLLevel},
  \lean{canonicalCondensation_of_VEqualsL}, and
  \lean{finiteCanonicalGCH_of_VEqualsL}; not a whole-collapse identification. \\
Positive shifted GCH switches & \Pstatus &
  \lean{shiftedSwitch} and \lean{lowerPreservingShiftedFlips_local}; the local
  predecessor-GCH chain condition is discharged by internal \(\Delta\)-systems. \\
Internal generalized \(\Delta\)-systems & \Pstatus &
  \lean{canonicalInternalDeltaSystems_of_pivotalRecursion}; no popular-fibre
  or ambient-cardinality shortcut. \\
Normalized small-section names & \Pstatus &
  \lean{smallSectionNames}, \lean{smallNameCode}, and
  \lean{currentSmallSectionPowerSetNameBound}; internal flattened codes, not
  a raw \lean{candidateSubsets} shortcut. \\
Finite FSS2 patterns & \Pstatus &
  \lean{exists_fss2PatternSequence} with a concrete constructor; every finite
  pattern extending the currently pressed buttons, with true values outside
  its finite domain—not every subset of \(\omega\) in one full product. \\
\bottomrule
\end{tabularx}}

\medskip

{\scriptsize
\centering
\setlength{\tabcolsep}{2pt}
\begin{tabularx}{0.97\linewidth}{@{}>{\raggedright\arraybackslash}p{0.25\linewidth}>{\raggedright\arraybackslash}p{0.12\linewidth}Y@{}}
\toprule
Claim & Status & Exact Lean scope \\
\midrule
Conditional wrappers & \Cstatus &
  Selected-generic, product-complement, shared-prefix and other interface
  reductions retain explicit inputs and are not dependencies of the bare
  theorem. \\
Original \(\omega_n^L\) buttons & Not claimed &
  Their independence in arbitrary extensions of \(L\) is unresolved in the
  cited aside and is not established here. \\
Universal full-product preservation & Not claimed &
  No arbitrary-generic complement theorem for the full-support FSS2 product
  is asserted. \\
Full-frame controls outside the cone & Not claimed &
  \lean{CTMForcingValidAt} is rooted; the older full-frame control goal is not
  resumed. \\
External-valuation S4.2 & Not claimed; separated &
  \lean{ax2_not_externalForcingValid} and
  \lean{hamkins_lowe_external_validity_mismatch} prove the mismatch. \\
Existence of a \(V=L\) root or ZFC consistency & Out of scope &
  The final theorem takes \(r\) and \(hr\) as inputs; it constructs neither
  the root nor a consistency proof. \\
Markov/general Birkhoff/CH lift & Out of scope &
  \lean{ae_limit_frequency_exists_of_birkhoff} is conditional; actual CTM
  forcing-trajectory and CH pushforward construction remains separate. \\
\bottomrule
\end{tabularx}}

\subsection{Adversarial audits of names, factors, and assembly}

The Phase-19 candidate was read and independently recompiled. Three reviews
covered name counting, factor certificates and final assembly, finding no
concrete gap. Their manifest pins pre-integration candidate SHA
\texttt{ff50d7bd\ldots}, with imported module SHA \texttt{5d24946e\ldots};
these are not audits of the released hash below. Current-hash evidence comes
from the integration, builds and axiom checks.

A documentary audit covered module census, scientific and bibliographic
claims, and release/LaTeX/roadmap hygiene. A further three-member audit
examined the full paper at the released hash; its accepted reports are
archived as \leanfile{current-source-sections-*.md}. Its review cycles corrected
the external-valuation and fresh-product genericity orders. Members worked
read-only, while builds and axiom checks are separate evidence. No self-review
is called independent.

A clean \texttt{\#print axioms} report is not, by itself, a statement-fidelity
proof. Semantic review therefore also checks binder order, shared witnesses,
implicit parameters, model-relative definitions and the exact meaning of
\lean{CTMForcingValidAt}, \lean{FSS2Button}, \lean{SetAt},
\lean{smallSubsetUniverse} and \lean{CanonicalInternalDeltaSystems}.

\subsection{Deterministic builds, axiom reports, and source hashes}

The sealed final module has SHA-256
\begin{center}
\small\texttt{9bcb489be20339dca8ba8b8340e6f2bc5e4f8325c7456672344377a147eeebd1}.
\end{center}

The release gate performs the following checks from the repository root:
\begin{itemize}[leftmargin=2em,itemsep=2pt,parsep=0pt,topsep=3pt]
  \item \texttt{lake --wfail build Standalone.HL.HamkinsLoweFinal}: 3,090 jobs,
        success;
  \item \texttt{lake --wfail build Standalone}: 8,730 jobs, success;
  \item build-wide axiom analysis: 2,176 reports in the target and 2,238 in
        the full library, all contained in
        \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound};
  \item \texttt{lake env lean --stdin}: 108 representative declarations,
        including the final theorem, with only those standard axioms;
  \item all seventeen HL hashes and \texttt{lakefile.toml}, totaling 18/18
        successful comparisons in \leanfile{SHA256SUMS};
  \item a frozen twenty-file baseline, comprising all seventeen HL sources and
        all three PDL sources, proving that documentary edits did not change a
        verified Lean file;
  \item a lexical code/comment distinction: zero forbidden declarations or
        tactics, with words \texttt{axiom}/\texttt{opaque} in prose reported
        separately rather than misclassified as commands;
  \item documentary identifier resolution, PDF freshness, no undefined
        references, no LaTeX warnings and no overfull/underfull boxes.
\end{itemize}

The seven legacy reports that print \texttt{choice} under
\lean{open Classical} are independently reprinted externally as
\lean{Classical.choice}; they are not additional axioms.

\subsection{Scope boundaries, release artifacts, and conclusion}

The authoritative package is \leanfile{results/HL_Integration/README.md}
\cite{HLIntegration}. Its principal files are:
\begin{itemize}[leftmargin=2em,itemsep=2pt,parsep=0pt,topsep=3pt]
  \item \leanfile{MODULES.md} and \leanfile{inventory.json}: expanded and
        machine-readable module inventories;
  \item \leanfile{SHA256SUMS}: the seventeen source hashes and
        \texttt{lakefile.toml};
  \item \leanfilelong{STANDALONE_LEAN_BASELINE.SHA256SUMS}: the frozen twenty-file
        HL+PDL baseline;
  \item \leanfile{axiom-commands.txt} and \leanfile{axioms.log}: the
        stdin-based audit, without creating a Lean source file;
  \item \leanfile{build.log} and \leanfile{build-standalone.log}: build evidence;
  \item \leanfile{build-axioms-summary.log}: build-wide axiom evidence;
  \item \leanfile{forbidden-constructs.log}: source-code evidence;
  \item \leanfile{paper-final.log} and \leanfile{latex-quality.log}: persistent
        LaTeX diagnostics after auxiliary-file cleanup;
  \item \leanfile{DOCUMENTATION_SHA256SUMS}: hashes of paper, PDF, roadmaps,
        scripts, inventories and audit reports;
  \item \leanfile{COMMIT_FILES.md}: an allowlist for a selective documentation
        commit, excluding all Lean sources and unrelated working-tree changes.
\end{itemize}

\begin{raggedright}
The historical \leanfile{Verify.lean} is intentionally excluded: the current
108-declaration audit uses \leanfile{axiom-commands.txt} via
\texttt{lake env lean --stdin}. Roadmap \leanfile{Suggested.lean} files remain
legacy proposal sketches, possibly containing \texttt{sorry}, and are not
release artifacts.
\end{raggedright}

The final page count and source/PDF hashes are recorded in
\leanfile{latex-quality.log} and \leanfile{DOCUMENTATION_SHA256SUMS}.
Rebuilding and checking the complete package is a single command:
\begin{lstlisting}[style=lean,language=bash]
results/HL_Integration/verify.sh
sha256sum -c results/HL_Integration/SHA256SUMS
sha256sum -c results/HL_Integration/STANDALONE_LEAN_BASELINE.SHA256SUMS
sha256sum -c results/HL_Integration/DOCUMENTATION_SHA256SUMS
\end{lstlisting}

No commit or push is part of this verification. Unrelated working-tree changes
are preserved rather than reverted, and the release is prepared for the
selective commit described above.

\paragraph{Conclusion.}
The completed development proves the rooted Hamkins--L\"owe equivalence for every
CTM root realizing \(V=L\), with first-order sentence valuations on its forcing
cone. The finite modal construction, relativized forcing semantics, internal
constructibility, shifted GCH switches, and normalized FSS2 buttons are integrated
without residual semantic constructor premises. The exclusions recorded above for
the original \(\omega_n^L\) buttons, universal full-product preservation,
full-frame control outside the root cone, and the unfinished ergodic extensions
delimit the result precisely.

\end{document}